\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\setlist{leftmargin=*,itemsep=.2em,topsep=.4em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{claim}[theorem]{Claim}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newcommand{\chis}{\chi'_s}
\newcommand{\out}{\operatorname{out}}
\newcommand{\kD}{k_D}
\newcommand{\certcommit}{eb1734a8ab5c4a1798afe252eeff59ba65840e30}
\newcommand{\certsha}{efacdfbb2d2bec19d75ab2d578259a54d5c82ba096d5768eceb6a776896a699c}
\newcommand{\leancommit}{2928ef5789f42bd9859f6dc562f6d54288f79431}
\allowdisplaybreaks
\tikzset{
  act/.style={circle,fill=black,draw=black,inner sep=1.5pt},
  inact/.style={circle,draw=black,fill=white,inner sep=1.5pt},
  vtx/.style={circle,fill=black,inner sep=1.2pt},
  mka/.style={line width=1.7pt,blue!70!black},
  mkb/.style={line width=1.7pt,red!75!black},
  nonedge/.style={densely dashed,red!75!black},
  box/.style={draw,rounded corners=2pt,align=center,inner sep=3.5pt,font=\scriptsize},
  dep/.style={->,semithick},
  band/.style={line width=5pt,black!20},
  blob/.style={circle,draw,fill=white,minimum size=.66cm,inner sep=0pt,font=\scriptsize},
  every picture/.style={>=Stealth}
}

\title{A proof of the Erd\H{o}s--Ne\v{s}et\v{r}il conjecture for large $\Delta$}
\hypersetup{pdftitle={A proof of the Erd\H{o}s--Ne\v{s}et\v{r}il conjecture for large \unichar{916}},
  pdfauthor={Ramon I. Garcia, Bernard Lidick\'y and Abhishek Methuku}}
\author{Ramon I. Garcia}
\author{Bernard Lidick\'y}
\address{Department of Mathematics, Iowa State University, Ames, Iowa}
\author{Abhishek Methuku}
\address{Department of Mathematics, University of Illinois Urbana-Champaign, Urbana, Illinois}
\date{}

\begin{document}
\begin{abstract}
A strong edge-colouring of a graph is a partition of its edges into induced matchings. In 1985, Erd\H{o}s and
Ne\v{s}et\v{r}il conjectured that every graph of maximum degree $\Delta$ has a strong edge-colouring with at
most $\Delta^2+\lfloor\Delta/2\rfloor^2$ colours, which would be best possible. We prove this conjecture for
all sufficiently large $\Delta$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A matching $M$ in a graph $G$ is \emph{induced} if no edge of $G$ joins two distinct edges of $M$. A
\emph{strong edge-colouring} of $G$ is a partition of $E(G)$ into induced matchings, and the \emph{strong
chromatic index} $\chis(G)$ is the least number of parts in such a partition. Equivalently,
$\chis(G)=\chi(L(G)^2)$, where $L(G)^2$ is the square of the line graph of $G$. Two edges of $G$ are
adjacent in $L(G)^2$ if they share a vertex or are joined by a third edge. We say that two such edges
\emph{conflict}. Strong edge-colourings were introduced by Fouquet and Jolivet~\cite{FJ}.

Let $G$ have maximum degree $\Delta$. An edge conflicts with at most $2\Delta(\Delta-1)$ other edges,
so colouring greedily gives $\chis(G)\le2\Delta^2-2\Delta+1$. On the other hand, for even $\Delta$,
replace each vertex of the cycle $C_5$ by an independent set of size $\Delta/2$ and each edge by a
complete bipartite graph. The resulting graph has maximum degree $\Delta$ and $\frac54\Delta^2$ edges,
and every two of its edges conflict, since some part meeting one edge is consecutive to a part
meeting the other (Figure~\ref{fig:overview}, left). For $\Delta=2q+1$, the same construction with parts of sizes
$q+1,q+1,q,q,q$ in cyclic order gives $\Delta^2+\lfloor\Delta/2\rfloor^2$ pairwise conflicting edges.
At a seminar in Prague in 1985, Erd\H{o}s and Ne\v{s}et\v{r}il conjectured that these examples
are extremal~\cite{Erdos}. We use the formulation in~\cite{FGST}.

\begin{conjecture}[Erd\H{o}s and Ne\v{s}et\v{r}il]\label{conj:EN}
Every graph $G$ of maximum degree $\Delta$ satisfies $\chis(G)\le\Delta^2+\lfloor\Delta/2\rfloor^2$.
\end{conjecture}

The conjecture is known for $\Delta\le3$ by work of Andersen~\cite{Andersen} and of Hor\'ak, Qing and
Trotter~\cite{HQT}. For $\Delta=4$ the conjectured bound is $20$. Huang, Santana and Yu~\cite{HSY}
proved an upper bound of $21$, improving on Cranston~\cite{Cranston}. For large $\Delta$, Molloy and
Reed~\cite{MR} were the first to improve the greedy bound by a constant factor, proving
$\chis(G)\le1.998\Delta^2$. Their approach, which colours the locally sparse graph $L(G)^2$ by a
semi-random procedure, was refined by Bruhn and Joos~\cite{BJ} to $1.93\Delta^2$, by Bonamy, Perrett and
Postle~\cite{BPP} to $1.835\Delta^2$, and by Hurley, de Joannis de Verclos and Kang~\cite{HJK} to
$1.772\Delta^2$. Davey, Hurley, de Joannis de Verclos, Kang and Volec~\cite{DHJKV} recently obtained
$1.73\Delta^2$ using flag algebras to bound the density of the neighbourhoods of $L(G)^2$, with further
improvements announced in~\cite{Wang1,KangHalf,Wang2}. For $C_4$-free graphs,
Mahdian~\cite{Mahdian} proved $\chis(G)\le(2+o(1))\Delta^2/\log\Delta$.
Bi, Bradshaw, Dhawan and Xu~\cite[Theorem~1.5]{BBDX} settled a conjecture of Mahdian in a stronger
form by proving $\chis(G)\le(1+o(1))\Delta^2/\log\Delta$ for $K_{t,t}$-free graphs with $t\ge2$ fixed.

A natural relaxation concerns \emph{strong cliques}, that is, sets of pairwise conflicting edges. Chung,
Gy\'arf\'as, Tuza and Trotter~\cite{CGTT} proved that a graph of maximum degree $\Delta$ in which every two
edges conflict has at most $\Delta^2+\lfloor\Delta/2\rfloor^2$ edges. Faudree, Schelp, Gy\'arf\'as and
Tuza~\cite[Conjecture~2]{FGST} conjectured that $\omega(L(G)^2)\le\Delta^2+\lfloor\Delta/2\rfloor^2$,
even for loopless multigraphs. For simple graphs, the bounds $\frac32\Delta^2$ of
\'Sleszy\'nska-Nowak~\cite{SN}, $\frac43\Delta^2$ of Faron and Postle~\cite{FP} and
$\frac{2607}{1987}\Delta^2$ of Kumar, Mohar and Pragada~\cite{KMP} were obtained by counting arguments.
Lu, Qiao, Ying and Song~\cite{LQYS} have announced a proof of the strong clique conjecture for
loopless multigraphs using flag algebras.

\subsection{Results}
Our main result confirms Conjecture~\ref{conj:EN} for all sufficiently large $\Delta$.

\begin{theorem}\label{thm:main}
There is an integer $\Delta_0$ such that every graph $G$ of maximum degree $\Delta\ge\Delta_0$ satisfies
\[
\chis(G)\le\Delta^2+\Bigl\lfloor\frac\Delta2\Bigr\rfloor^2 .
\]
\end{theorem}

The central step of the proof gives a statement for every maximum degree. The \emph{fractional strong
chromatic index} $\chi'_{s,f}(G)$ is the fractional chromatic number of $L(G)^2$.

\begin{theorem}\label{thm:frac}
Every graph $G$ of maximum degree $\Delta\ge1$ satisfies $\chi'_{s,f}(G)\le\frac54\Delta^2$. In particular,
every set of pairwise conflicting edges of $G$ has size at most $\frac54\Delta^2$.
\end{theorem}

Theorem~\ref{thm:frac} is sharp for every even $\Delta$ and gives the conjectured bound on strong
cliques in this case.
Earlier upper bounds on $\chi'_{s,f}(G)$ include $\frac74\Delta^2$ due to
\'Sleszy\'nska-Nowak~\cite{SN} and $\frac53\Delta^2$ due to Faron and Postle~\cite{FP}.
For bipartite graphs with maximum degrees $\Delta_A$ and $\Delta_B$ on the two
sides, Luo, Yu and Zhou~\cite{BQfrac} proved the fractional bound $\Delta_A\Delta_B$.

\subsection{Outline of the proof}\label{sec:outline}
Throughout, $D$ is a positive integer bounding the maximum degree. Write
$N=D^2$ and $\kD=D^2+\lfloor D/2\rfloor^2$. For all sufficiently large $D$
we prove $\chis(G)\le\kD$ whenever $\Delta(G)\le D$, keeping $D$ fixed even
when we pass to a smaller graph.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize]
  % ---- the blow-up ----
  \begin{scope}
  \foreach \i in {0,...,4}{ \coordinate (c\i) at ({90+72*\i}:1.4); }
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/0}{ \draw[band] (c\i)--(c\j); }
  \foreach \i in {0,...,4}{ \node[blob] at (c\i) {}; }
  \coordinate (p0) at ($(c0)+(-.08,.08)$);
  \coordinate (p1) at ($(c1)+(.05,.1)$);
  \coordinate (p2) at ($(c2)+(-.03,-.05)$);
  \coordinate (p3) at ($(c3)+(-.05,-.08)$);
  \draw[mka] (p0)--(p1);
  \draw[mkb] (p2)--(p3);
  \draw[densely dotted,very thick] (p1)--(p2);
  \foreach \q in {p0,p1,p2,p3}{ \node[vtx] at (\q) {}; }
  \node[font=\scriptsize,align=center] at (0,-1.95) {parts of size $\Delta/2$;\\ a band joins all pairs};
  \end{scope}
  % ---- the roadmap ----
  \begin{scope}[shift={(3.75,.15)}]
  \node[box] (I)   at (0,0)      {Section~\ref{sec:process}\\ drift lemma};
  \node[box] (III) at (2.35,0)    {Section~\ref{sec:samplers}\\ local rules};
  \node[box] (IV)  at (2.35,-1.25){Section~\ref{sec:rounding}\\ rounding};
  \node[box] (II)  at (2.35,1.25) {Section~\ref{sec:flag}: loss inequality\\ $\Lambda=\tfrac52$, with slack};
  \node[box] (V)   at (6.05,1.25) {Section~\ref{sec:stability}: no region $\Rightarrow$\\ loss inequality, $\Lambda=\tfrac52-\beta$};
  \node[box] (P)   at (6.05,0)    {Proposition~\ref{prop:interface}: loss inequality\\ $\Rightarrow\ \chis\le(\Lambda/2+\eps)D^2$};
  \node[box] (VI)  at (6.05,-1.25){Section~\ref{sec:extension}: a colouring\\ extends across a region};
  \node[box,very thick] (VII) at (9.5,0) {Section~\ref{sec:mainproof}\\ Theorem~\ref{thm:main}};
  \draw[dep] (I)--(III); \draw[dep] (III)--(P);
  \draw[dep] (IV.east)--++(.75,0)|-([yshift=-5pt]P.west);
  \draw[dep] (II)--(V); \draw[dep] (P)--(VII);
  \draw[dep] (V.east)-|(VII.north); \draw[dep] (VI.east)-|(VII.south);
  \end{scope}
\end{tikzpicture}
\caption{Left: the balanced blow-up of $C_5$, with parts of size $\Delta/2$. The two thick edges conflict because the dotted
edge joins them, and the same happens for any two edges. Right: how the sections of the proof depend
on each other.}\label{fig:overview}
\end{figure}

Consider a counterexample with the fewest vertices for fixed $D$.
It cannot contain even an approximate blow-up of $C_5$, meaning five disjoint sets
of size about $D/2$ in which each vertex sees almost all of both neighbouring
sets (Definition~\ref{def:region}). We could delete such a region with a few
extra vertices, colour the smaller graph, then extend the colouring
by Theorem~\ref{thm:extension}. This is where we need
the precise value of $\kD$ for odd $D$.

For graphs without such a region we will beat $\tfrac54D^2$ by a fixed proportion.
The link between structure and colouring is a bound on how much of a suitable potential
we lose when adding one random edge to an induced matching, in the spirit of Shearer's
proof of his bound on the independence number of triangle-free graphs~\cite{Shearer}.
\begin{itemize}
\item Sections~\ref{sec:process} and~\ref{sec:flag} prove this \emph{loss inequality} with constant $\Lambda=5/2$,
which is tight for the balanced blow-up of $C_5$. The proof is a sum-of-squares argument in the style of
Razborov's flag algebras~\cite{Razborov}. A computer-verified identity gives a saving for each small pattern absent from
the balanced blow-up. Section~\ref{sec:stability} (Lemma~\ref{lem:stability}) turns these savings into a uniform improvement
$\Lambda=5/2-\beta$ in the absence of a region.
\item Sections~\ref{sec:samplers} and~\ref{sec:rounding} convert the inequality into a colouring with at most
$(\Lambda/2+o(1))D^2$ colours (Proposition~\ref{prop:interface}). We first make the matching decisions local,
then use many independent matchings in successive rounds.
\end{itemize}
Section~\ref{sec:mainproof} combines the two arguments (Figure~\ref{fig:overview}, right).
Theorem~\ref{thm:frac} follows from the loss inequality with $\Lambda=5/2$ by linear programming
duality; we prove it at the end of Section~\ref{sec:flag}.

The only computer-assisted step is the identity in Claim~\ref{claim:cert}. Two independent programs
verify it in exact rational arithmetic. Appendix~\ref{app:verify} explains how to run them and describes
a Lean formalization of the main results.

\subsection{Notation}
All graphs are finite and simple. We write $[k]=\{1,\ldots,k\}$
and $(x)_+=\max\{x,0\}$. Unsubscripted logarithms are natural.

% =====================================================================================
\section{The greedy induced matching and the drift lemma}\label{sec:process}
% =====================================================================================

Give each edge $e$ of a graph $H$ a ringing time $\tau_e\in(0,\infty]$, with finite times
distinct. Scan the finite times in order, accepting an edge if it conflicts with
no earlier accepted edge. The edges accepted by time $t$ form an induced matching $M_t$.

Equivalently, accept an edge $e=xy$ if still present when it rings, then delete
\[
 B_H(e)=N_H(x)\cup N_H(y).
\]
Indeed, this set contains $x,y$, and the edges meeting it are precisely $e$ and its
conflicts (Figure~\ref{fig:accept}). The remaining graph $H_t=H-\bigcup_{e\in M_t}B_H(e)$ is induced, so
at any later step we may compute the deletion in the current graph $J$,
since $B_J(e)=B_H(e)\cap V(J)$ for $e\in E(J)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \draw[rounded corners=12pt,densely dashed,fill=black!6] (-2.9,-1.0) rectangle (2.9,1.15);
  \node at (0,1.42) {$B_H(e)=N_H(x)\cup N_H(y)$};
  \node[vtx,label=below:$x$] (x) at (-.7,0) {};
  \node[vtx,label=below:$y$] (y) at (.7,0) {};
  \draw[mka] (x)--node[above,black]{$e$}(y);
  \foreach \k/\yy in {1/.75,2/.1,3/-.55}{
     \node[vtx] (a\k) at (-2.2,\yy) {}; \draw (x)--(a\k);
     \node[vtx] (b\k) at (2.2,\yy) {}; \draw (y)--(b\k);
  }
  \node[vtx] (o1) at (-4.8,.75) {};
  \draw (a1)--node[below,font=\scriptsize,pos=.72]{destroyed}(o1);
  \node[vtx,label=above:$u$] (u) at (4.3,.6) {};
  \node[vtx,label=below:$v$] (v) at (4.3,-.5) {};
  \draw[mkb] (u)--node[right,black]{$f$}(v);
  \draw[densely dotted,thick] (u)--(b1) (u)--(b2) (v)--(b3);
  \node[vtx] (o2) at (5.6,.9) {}; \node[vtx] (o3) at (5.6,-.8) {};
  \draw (u)--(o2) (v)--(o3);
\end{tikzpicture}
\caption{Accepting $e=xy$ deletes the shaded set, destroying $e$ and every edge that conflicts
with it. The edge $f=uv$ survives and keeps its weight, but its ends lose the three dotted edges.
Its deficit $s$ grows by $3/D$, so its contribution to the potential \emph{increases} from
$w_f\Phi(s)$ to $w_f\Phi(s+3/D)$.}\label{fig:accept}
\end{figure}

\subsection{What does one acceptance cost?}
For nonnegative edge weights
$w$ write $w(F)=\sum_{e\in F}w_e$ and $W_2=\sum_e w_e^2$. We call $(H,w,D)$
a \emph{weighted host} when $\Delta(H)\le D$ and $W_2>0$. On a subgraph we use the same weights and the same $D$. Define the vertex and edge \emph{deficits} by
\[
 x_v=1-d_H(v)/D,\qquad s_H(uv)=x_u+x_v\in[0,2].
\]
Following the idea of tracking a degree-dependent potential~\cite{Shearer}, put
\[
 P_H(w)=\sum_{f\in E(H)}w_f\,\Phi(s_H(f)),\qquad \Phi(s)=2+s+2s^2.
\]
Since $2\le\Phi\le12$ on $[0,2]$,
\begin{equation}\label{eq:Pbounds}
 2w(E(H))\le P_H(w)\le12w(E(H)).
\end{equation}
Accepting $e$ costs the contributions of all destroyed edges, less a credit
for each surviving edge whose endpoints lose neighbours. Its weight stays
fixed while its deficit and hence its contribution increase (Figure~\ref{fig:accept}). The net loss is
\[
 L_H(e;w)=P_H(w)-P_{H-B_H(e)}(w),
\]
where the second potential uses the degrees in the smaller graph.

\begin{definition}\label{def:LI}
Let $G$ be a graph with $\Delta(G)\le D$ and let $\Lambda>0$. We say that $G$ \emph{satisfies the loss inequality
with constant $\Lambda$} if
\begin{equation}\label{eq:losshyp}
\sum_{e\in E(H)}w_e\,L_H(e;w)\ \le\ \Lambda\,D^2\sum_{e\in E(H)}w_e^2
\end{equation}
for every induced subgraph $H$ of $G$ and every $w\colon E(H)\to[0,\infty)$.
\end{definition}

Dividing by $w(E(H))$ when positive, we get the following interpretation.
Choose an edge with probability proportional to its weight. Its expected cost
is at most $\Lambda N$ times its expected weight. We require this on every
induced subgraph so that we can repeat the step.

\subsection{Exponential clocks}
Give edges independent exponential ringing times of rates $r_e=cw_e$, with $c>0$.
Thus $\Prob(\tau_e>t)=e^{-r_et}$ for finite $t\ge0$, and a zero-rate clock
never rings. Almost surely the finite times are distinct. We will need both
the expected gain up to a deadline $T$ and a way to bound the potential still
left then.

\begin{lemma}[Drift]\label{lem:drift}
Suppose $H$ satisfies the loss inequality with constant $\Lambda$, and let
$w\colon E(H)\to[0,\infty)$. With independent clocks of rates $r_e=cw_e$ as above,
for $0\le T\le\infty$ we have
\begin{equation}\label{eq:drift}
 P_H(w)\ \le\ \Lambda D^2\,\E\, w(M_T)+\E\, P_{H_T}(w).
\end{equation}
Moreover, for $0<T<\infty$ and every edge $e$,
\begin{equation}\label{eq:survive}
 \Prob(e\in M_T)\ \ge\ r_eT\,\Prob(e\in E(H_T)).
\end{equation}
\end{lemma}

\begin{proof}
For~\eqref{eq:drift} induct on $|E(H)|$ for all deadlines simultaneously.
Write $X_T=\Lambda Nw(M_T)+P_{H_T}(w)$. Put $W=w(E(H))$.
We must show $\E X_T\ge P_H(w)$. If no clock rings by $T$ then $M_T=\varnothing$,
$H_T=H$ and $X_T=P_H(w)$. This covers $T=0$ and $W=0$,
in particular the base case of no edges.

Otherwise condition on the first ring time $t\le T$ and on the edge $e$ that rings.
Nothing has been deleted yet, so $e$ is accepted. The joint density of $(e,t)$ is
$cw_e e^{-cWt}$, obtained by multiplying the density of $\tau_e$ by the
probability that all other clocks exceed $t$. Hence at any fixed time the ringing edge
has law $w_e/W$. By memorylessness the clocks on $H'=H-B_H(e)$ restart at time $t$,
independently and with their original rates, and from then on we run the greedy process
of $H'$ with deadline $T-t$. Thus $X_T=\Lambda Nw_e+X'_{T-t}$, where $X'$ is the
corresponding quantity for $H'$. This induced subgraph still
satisfies the loss inequality and has fewer edges, so by induction the
conditional expectation of $X_T$ is at least
$\Lambda Nw_e+P_{H'}(w)=P_H(w)+\Lambda Nw_e-L_H(e;w)$.
Averaging over $e$ at this fixed time gives at least
\[
 P_H(w)+\frac1W\sum_e w_e\bigl(\Lambda Nw_e-L_H(e;w)\bigr)\ge P_H(w)
\]
by~\eqref{eq:losshyp}. Averaging over the first ring time proves~\eqref{eq:drift}.

For~\eqref{eq:survive}, silence just the clock of $e$ and let $A$ be the event
that $e$ remains at time $T$ in this modified process. It is independent of $\tau_e$.
The two processes agree until $e$ rings. So in the original process $e$ remains
at $T$ exactly on $A\cap\{\tau_e>T\}$, since any edge that has rung is gone.
On $A\cap\{\tau_e\le T\}$ it is still present when it rings, and so is accepted. Thus
\[
 \Prob(e\in M_T)\ge\Prob(A)(1-e^{-r_eT})
 \ge r_eT\,\Prob(A)e^{-r_eT}=r_eT\,\Prob(e\in E(H_T)),
\]
using $e^x\ge1+x$.
\end{proof}

Taking $T=\infty$ leaves only edges of weight zero, since every
positive-weight edge has rung. With~\eqref{eq:Pbounds}, this gives
\begin{equation}\label{eq:capture}
 \E w(M_\infty)\ge \frac{2}{\Lambda N}\,w(E(H)).
\end{equation}
In particular, the constant $5/2$ proved next will give precisely
the reciprocal of $5D^2/4$ as the fraction captured.

\begin{remark}[The choice of the potential]\label{rem:potential}
Suppose that $\Phi$ is replaced by a continuous $f\colon[0,2]\to\mathbb R$ with
$f(0)=2$ and a right derivative at $0$. We derive three necessary conditions for
the loss inequality~\eqref{eq:losshyp} to hold with $\Lambda=5/2$ for all graphs, using unit weights. In this case the inequality
bounds the average loss over the edges by $5D^2/2$.

\emph{Regular graphs of large girth.} For each $D\ge3$ take a $D$-regular graph
with no cycle of length less than eight~\cite{ES}. For any edge $xy$, $B_H(xy)$ contains $2D$ vertices and
induces a tree with $2D-1$ edges. Exactly $2D^2-2D+1$ edges are deleted.
There are $2(D-1)^2$ vertices at distance two from $\{x,y\}$. Each loses one neighbour,
and no two of them are adjacent. Indeed, a repeated vertex on these branches or an
edge between their ends would give a cycle of length at most six. Thus precisely
$2(D-1)^3$ surviving edges have one endpoint of degree $D-1$ and the other of degree
$D$, and all other survivors have unchanged degrees. Consequently
\[
  2(2D^2-2D+1)-2(D-1)^3\bigl(f(1/D)-2\bigr)\le \tfrac52D^2 .
\]
Divide by $D^2$ and let $D\to\infty$ to obtain $4-2f'_+(0)\le5/2$, or $f'_+(0)\ge3/4$.

\emph{Smaller five-cycle blow-ups.} With $q$ vertices per part and $2q\le D$, every
edge has $s=2-4q/D$ and every deletion destroys all $5q^2$ edges. Hence
$5q^2 f(s)\le5D^2/2$. Substituting $q/D=(2-s)/4$ and using continuity gives
$f(s)\le8/(2-s)^2$ for $0\le s<2$.

\emph{Deleting perfect matchings.} In a five-cycle blow-up with $q\ge2$ vertices per
part, label the vertices of each part by $[q]$. Keep a pair in consecutive parts
exactly when the labels differ. Now $D=2(q-1)$ and the initial potential is $10q(q-1)$.
Consider an edge from label $i$ in part $0$ to label $j$ in part $1$.
After deletion, the parts $4,0,1,2$ have just one vertex each, with labels $i,j,i,j$
respectively, and all of part $3$ remains. The four singletons give three edges.
There are also $2(q-1)$ edges to part $3$, each joining a vertex of degree $q$ to
one of degree at most two. On these edges $s\to3/2$ uniformly as $q\to\infty$.
By symmetry the final potential after this one step is the same for each choice of
edge, and must be at least $10q(q-1)-5D^2/2=10(q-1)$. Divide by $2(q-1)$ and pass to
the limit. The three edges contribute $o(1)$ after division, so $f(3/2)\ge5$.

The last two conditions force a linear $f$ to have slope exactly $2$, by evaluation
at $3/2$ and comparison of right derivatives at $0$, respectively. Our choice
$\Phi(s)=2+s+2s^2$ has $\Phi'(0)=1$ and $\Phi(3/2)=8$. Moreover, for $0\le s\le2$,
\[
 8-(2-s)^2\Phi(s)=s(4-6s+7s^2-2s^3)\ge s\bigl(1+3(s-1)^2\bigr).
\]
These examples motivate the choice. Its sufficiency is proved in Section~\ref{sec:flag}.
\end{remark}

% =====================================================================================
\section{The main inequality with slack}\label{sec:flag}
% =====================================================================================

We prove~\eqref{eq:losshyp} with $\Lambda=5/2$ and identify where it has slack.
Fix a weighted host $(H,w,D)$ and call $\sum_e w_e L_H(e;w)/(D^2W_2)$ the
\emph{normalised loss}. Following the flag algebra method~\cite{Razborov,LocalFlags},
we express this quantity in terms of small graph counts and prove an upper bound
by subtracting sums of squares. The coefficient identity in Claim~\ref{claim:cert} is the only computer-assisted step.

\subsection{Configurations, patterns and densities}\label{sec:patterns}

The term $w_ew_f$ of the quadratic form $\sum_ew_eL_H(e;w)$ arises when we accept $e$ and measure the change of
the contribution of $f$ to the potential. Thus we mark two edges, which may coincide. For each fixed adjacency pattern of the endpoints, the multiplier of
$w_ew_f$ is a polynomial in the deficits $x_v=1-d_H(v)/D$ and in normalised counts of neighbours in $B_H(e)$.
We count neighbours \emph{with replacement}, since the square of a degree includes
the diagonal. Each neighbour of $v$ has weight $1/D$, leaving weight $x_v$
for a formal \emph{leaf} at $v$.

\begin{definition}\label{def:pattern}
A \emph{configuration} is a finite graph whose vertices, called \emph{positions}, are each \emph{active} or
\emph{inactive}, such that the active positions induce a nonempty connected graph and every inactive
position has exactly one neighbour, which is active. We call the inactive positions \emph{leaves}. A
\emph{pattern} is a configuration on at most seven positions together with two edges between active
positions, the \emph{marks}, which may coincide. Patterns are considered up to isomorphisms preserving
statuses and the unordered pair of marks, including multiplicity.
\end{definition}

Figure~\ref{fig:patterns} shows the patterns we will need in Section~\ref{sec:stability} and one example with distinct marks.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.9,
   mk2/.style={double,double distance=1.3pt,line width=1.1pt}]
  % K_0
  \begin{scope}[shift={(0,0)}]
    \node[act] (a) at (0,0) {}; \node[act] (b) at (0,1) {};
    \draw[mk2] (a)--(b);
    \node[font=\footnotesize] at (0,-.65) {$K_0$};
  \end{scope}
  % K_wedge
  \begin{scope}[shift={(1.9,0)}]
    \node[act] (a) at (0,0) {}; \node[act] (b) at (0,1) {}; \node[inact] (l) at (.8,1.3) {};
    \draw[mk2] (a)--(b); \draw (b)--(l);
    \node[font=\footnotesize] at (.2,-.65) {$K_\wedge$};
  \end{scope}
  % K_triangle
  \begin{scope}[shift={(4.0,0)}]
    \node[act] (a) at (0,0) {}; \node[act] (b) at (1,0) {}; \node[act] (c) at (.5,.87) {};
    \draw[mk2] (a)--(b); \draw (a)--(c)--(b);
    \node[font=\footnotesize] at (.5,-.65) {$K_\triangle$};
  \end{scope}
  % K_P
  \begin{scope}[shift={(6.3,0)}]
    \node[act] (a) at (0,.9) {}; \node[act] (b) at (0,0) {}; \node[act] (c) at (1,0) {}; \node[act] (d) at (1,.9) {};
    \draw (a)--(b); \draw[mk2] (b)--(c); \draw (c)--(d);
    \node[font=\footnotesize] at (.5,-.65) {$K_P$};
  \end{scope}
  % K_C
  \begin{scope}[shift={(9.1,.45)}]
    \foreach \i in {0,...,4}{ \node[act] (v\i) at ({-126+72*\i}:.72) {}; }
    \draw[mk2] (v0)--(v1); \draw (v1)--(v2)--(v3)--(v4)--(v0);
    \node[font=\footnotesize] at (0,-1.1) {$K_C$};
  \end{scope}
  % Monomial -4 x_u b_v for surviving edge uv
  \begin{scope}[shift={(11.1,0)},font=\scriptsize]
    \node[act,label=left:$x$] (x) at (0,1.15) {};
    \node[act,label=left:$y$] (y) at (0,0) {};
    \node[act,label=above:$u$] (u) at (2,1.15) {};
    \node[act,label=right:$v$] (v) at (2,0) {};
    \node[act,label=below:$z$] (z) at (1,.63) {};
    \node[inact] (l) at (2.75,1.45) {};
    \draw[mka] (x)--(y);
    \draw[mkb] (u)--(v);
    \draw (x)--(z)--(v) (u)--(l);
    \node[font=\footnotesize] at (1,-.65) {$-4x_ub_v$};
  \end{scope}
\end{tikzpicture}
\caption{Active positions are solid, leaves hollow. A double line carries both marks.
The final pattern has separate marks $xy,uv$ and illustrates the expansion
of~\eqref{eq:cef}.}\label{fig:patterns}
\end{figure}

Fix a labelled representative of a pattern
$K$ with active positions $A$ and marks $e,f$. A map $\pi\colon A\to V(H)$
is \emph{faithful} if two distinct positions are adjacent exactly when their
images are adjacent. Faithful maps need not be injective. Two positions with the same image must be nonadjacent
and must have identical neighbourhoods in $A$. Write $\pi(uv)=\pi(u)\pi(v)$ for the image
of an edge. We define the \emph{density} of $K$ by
\begin{equation}\label{eq:tK}
t_K=t_K(H,w,D)=\frac{1}{2\,D^{|A|-2}\,W_2}\sum_{\pi\text{ faithful}}w_{\pi(e)}\,w_{\pi(f)}
\prod_{\ell\notin A}x_{\pi(p_\ell)},
\end{equation}
where the product is over the leaves $\ell$ of $K$ and $p_\ell$ is the neighbour of the leaf $\ell$. The sum is
over maps of the fixed labelled representative, with no division by automorphisms. It does not depend on the choice
of the representative, since relabelling gives a weight-preserving bijection of maps.

\smallskip\noindent\textbf{Counting leaves.}
Give each vertex $v$ of $H$ a supply of $D-d_H(v)=Dx_v$ dummy neighbours
private to $v$. In a \emph{placement}, map active positions faithfully to $H$
and assign each leaf independently to a dummy neighbour of its parent's image,
with repetition allowed. Check adjacency only between active positions.
Equivalently, $t_K$ is the sum of the two-mark products over placements
divided by $2W_2D^{|V(K)|-2}$, since each leaf multiplies the denominator by $D$ and has $Dx_{\pi(p_\ell)}$ choices. We use this convention for
types and flags too.

\subsection{Flags and gluings}\label{sec:flags}

To obtain squares we count pairs of extensions of the same labelled graph.
Each extension carries one of the two marks in~\eqref{eq:tK}.

\begin{definition}\label{def:flag}
A \emph{type} is a graph $\sigma$ on $r\in[5]$ labelled positions, each active or inactive, with at least
one active position, in which every inactive position has exactly one neighbour, which is active. A
\emph{$\sigma$-flag} is a configuration with one mark, an edge between active positions, whose first $r$ positions
induce $\sigma$ with the same statuses, and which has at most $\min\{2,\lfloor(7-r)/2\rfloor\}$ further positions.
\end{definition}

The active positions of a type need not induce a connected graph. We call the labelled copy of $\sigma$
the \emph{root} of a $\sigma$-flag and its other positions \emph{new}.

\begin{definition}\label{def:gluing}
Let $F,F'$ be two $\sigma$-flags on otherwise disjoint sets of positions. Identify equally labelled root positions
and add any set of edges, each joining a new active position of $F$ to a new active position of $F'$, keeping
the two marks. Each choice of the added edges gives one \emph{gluing} of $F$ and $F'$. Distinct choices are
counted separately even if they yield isomorphic graphs.
\end{definition}

A gluing is a configuration. Indeed, its inactive positions are still leaves at
active positions, and its active positions induce a connected graph, because those of $F$ and of $F'$ do
and both contain the active positions of $\sigma$. The size restriction on the flags ensures that every
gluing has at most seven positions, so that a gluing together with its two marks is a pattern
(Figure~\ref{fig:gluing}(b)).

\subsection{Four facts about the density vector}

The advantage of counting with replacement is that both the degree identities
and the formulas for products of flag counts are \emph{exact} for every finite $H$, with no error terms.

\begin{lemma}\label{lem:rows}
For every weighted host $(H,w,D)$, the vector $t=(t_K)_K$ defined in~\eqref{eq:tK} has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{r:nonneg} \textup{(Nonnegativity.)} $t_K\ge0$ for every pattern $K$, and $t_{K_0}=1$ for the pattern
$K_0$ consisting of a single edge with $e=f$.
\item\label{r:deg} \textup{(Degree identities.)} Let $K$ be a pattern with at most six positions and let $u$
be an active position. Then $t_K=\sum_{K'}t_{K'}$, where the sum is over the labelled extensions of a fixed
representative of $K$ obtained by adding one position adjacent to $u$.
The new position is either an inactive leaf at $u$ or an active position with an
arbitrary set of further active neighbours and no inactive neighbours.
Each extension contributes the density of
its underlying pattern $K'$, so isomorphic extensions contribute with multiplicity.
\item\label{r:psd} \textup{(Squares.)} Let $\sigma$ be a type and $F_1,\dots,F_d$ be $\sigma$-flags. Let
$M(t)$ be the $d\times d$ matrix whose $(i,j)$ entry is $\sum t_K$, the sum being over the gluings $K$ of $F_i$
and $F_j$. Then $M(t)$ is positive semidefinite.
\item\label{r:obj} \textup{(Objective.)} There is an explicit linear form $o$, supported on $61$ patterns
with at most six positions, such that
\[
\frac{1}{D^2W_2}\sum_{e\in E(H)}w_eL_H(e;w)-\frac52=\sum_Ko_Kt_K .
\]
\end{enumerate}
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.95,
   mk2/.style={double,double distance=1.3pt,line width=1.1pt}]
  % ---- (a) degree identity ----
  \begin{scope}[shift={(.2,3.1)},font=\scriptsize]
    \node[font=\footnotesize] at (-1.1,.35) {(a)};
    \foreach \sx/\kind in {0/0,2.7/1,6.2/2,10.3/3}{
      \begin{scope}[shift={(\sx,0)}]
        \node[act,label=below:$u$] (a) at (0,0) {}; \node[act,label=below:$v$] (b) at (1,0) {};
        \draw[mk2] (a)--(b);
        \ifcase\kind
        \or \node[inact] (l) at (-.35,.85) {}; \draw (a)--(l);
        \or \node[act] (l) at (-.35,.85) {}; \draw (a)--(l);
        \or \node[act] (l) at (.5,.85) {}; \draw (a)--(l)--(b);
        \fi
      \end{scope}
    }
    \node[font=\normalsize] at (1.75,.3) {$=$};
    \node[font=\normalsize] at (4.6,.3) {$+$};
    \node[font=\normalsize] at (8.4,.3) {$+$};
    \node at (.5,-.95) {$1$};
    \node at (3.2,-.95) {$x_u$};
    \node at (6.7,-.95) {$\bigl(d_H(u)-|N_H(u)\cap N_H(v)|\bigr)/D$};
    \node at (10.8,-.95) {$|N_H(u)\cap N_H(v)|/D$};
  \end{scope}
  \node[font=\footnotesize] at (-.9,.5) {(b)};
  % flag F
  \begin{scope}[shift={(0,0)}]
    \node[act,label={[font=\scriptsize]below:$1$}] (r) at (0,0) {};
    \node[act] (a) at (-.6,1) {};
    \draw[mka] (r)--(a);
    \draw (r) circle[radius=5.5pt];
    \node[font=\footnotesize] at (-.3,-.8) {flag $F$};
  \end{scope}
  \node at (1.0,.5) {$\times$};
  \begin{scope}[shift={(2.0,0)}]
    \node[act,label={[font=\scriptsize]below:$1$}] (r) at (0,0) {};
    \node[act] (a) at (.6,1) {};
    \draw[mkb] (r)--(a);
    \draw (r) circle[radius=5.5pt];
    \node[font=\footnotesize] at (.3,-.8) {flag $F$};
  \end{scope}
  \node at (3.6,.5) {$\longrightarrow$};
  \begin{scope}[shift={(5.2,0)}]
    \node[act,label={[font=\scriptsize]below:$1$}] (r) at (0,0) {};
    \node[act] (a) at (-.6,1) {}; \node[act] (b) at (.6,1) {};
    \draw[mka] (r)--(a); \draw[mkb] (r)--(b);
    \draw (r) circle[radius=5.5pt];
    \node[font=\footnotesize] at (0,-.8) {path};
  \end{scope}
  \node at (6.6,.5) {$+$};
  \begin{scope}[shift={(8.0,0)}]
    \node[act,label={[font=\scriptsize]below:$1$}] (r) at (0,0) {};
    \node[act] (a) at (-.6,1) {}; \node[act] (b) at (.6,1) {};
    \draw[mka] (r)--(a); \draw[mkb] (r)--(b); \draw (a)--(b);
    \draw (r) circle[radius=5.5pt];
    \node[font=\footnotesize] at (0,-.8) {triangle};
  \end{scope}
  \node[font=\footnotesize,align=left,anchor=west] at (9.6,.5)
    {$t_{\text{path}}+t_{\text{triangle}}=$\\[3pt]
     $\displaystyle\frac{1}{2DW_2}\sum_{u\in V(H)}\Bigl(\sum_{v\in N_H(u)}w_{uv}\Bigr)^{\!2}$};
\end{tikzpicture}
\caption{(a) The degree identity for $K_0$ at the position $u$. Under each
term is its multiplier for a fixed oriented image $uv$. The multipliers sum to one.
(b) Gluing two copies of a flag at one active root (circled). The diagonal terms of the square come from
placements identifying the two ends of the path.}\label{fig:gluing}
\end{figure}

\begin{proof}
\ref{r:nonneg} All factors are nonnegative. Each edge contributes its squared
weight twice to the numerator for $K_0$, once per orientation.

\smallskip\noindent
\ref{r:deg} Each placement has exactly $D$ extensions. Choose a neighbour
of the image of $u$. A dummy gives a leaf. A real neighbour determines all
adjacencies of the new active position to old active positions, even if it
has already been used. Each choice therefore contributes to exactly one
labelled extension, and every extended placement arises this way.
The factor $D$ cancels the extra $D$ in the denominator.
For instance, extending the first endpoint of $K_0$ gives a leaf, a path
or a triangle (Figure~\ref{fig:gluing}(a)). For an oriented image $uv$, the path count includes drawing
$v$ again as the new neighbour of $u$. Without this choice the three multipliers
would sum to $1-1/D$.

\smallskip\noindent
\ref{r:psd} Fix a placement $\rho$ of the $r$ root positions. For each $F_i$ let
$Z_i(\rho)$ be the sum of the mark weights over placements extending $\rho$,
divided by $D^{|V(F_i)|-r}$. Then
\[
 M_{ij}(t)=\frac{D^2}{2W_2D^r}\sum_\rho Z_i(\rho)Z_j(\rho).
\]
Indeed, two such placements specify a unique gluing by joining new active
positions across the two flags exactly when their images are adjacent.
Coincident images give a non-edge. Conversely a placement of a gluing
restricts to such a pair. Root leaves are assigned just once, and the gluing
has $r+(|V(F_i)|-r)+(|V(F_j)|-r)$ positions, giving the stated factor.
Thus $c^\top M(t)c$ is a positive multiple of
$\sum_\rho(\sum_i c_i Z_i(\rho))^2$ for every $c\in\mathbb R^d$
(Figure~\ref{fig:gluing}(b)).

\smallskip\noindent
\ref{r:obj} \emph{Expanding the loss.} We have
\[
 \sum_{e}w_eL_H(e;w)=\sum_{(e,f)}w_ew_f\,c(e,f),
\]
where the sum is over ordered pairs of edges, allowing $e=f$, and
$c(e,f)$ is the decrease of $\Phi$ at $f$ when $e$ is accepted (the full value $\Phi(s_H(f))$ if $f$ is destroyed). Write
$e=xy$, $f=uv$, $s=x_u+x_v=s_H(f)$ and
\[
 b_p=\frac{|N_H(p)\cap B_H(e)|}{D}\quad(p=u,v),\qquad b=b_u+b_v .
\]
Then
\begin{equation}\label{eq:cef}
 c(e,f)=
 \begin{cases}
  2+s+2s^2,&\text{if $f$ has an endpoint in $B_H(e)$},\\
  -(1+4s)\,b-2b^2,&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed, in the first case $f$ is destroyed and loses $\Phi(s)$. In the second case $f$ survives, its endpoints
lose $Db_u$ and $Db_v$ neighbours, its new deficit is $s+b$, and $\Phi(s)-\Phi(s+b)=-(1+4s)b-2b^2$.

\emph{Oriented pairs.} Take four labelled active
positions $x,y,u,v$ with marks $xy$ and $uv$. Sum over both orientations of
each edge independently. This counts every ordered pair $(e,f)$ four times,
including a repeated edge. Given oriented images of the two marks, let $S$ be the set of those \emph{cross pairs}
among $xu,xv,yu,yv$ whose images are adjacent in $H$. The specified map into $V(H)$ is faithful for exactly one
labelled graph on the four positions, namely the one with edge set $\{xy,uv\}\cup S$. So the oriented sum splits
according to $S$ into sums over faithful maps. The edge $f$ has an endpoint in $B_H(e)$ if and only if
$S\ne\varnothing$. This includes all pairs sharing an endpoint, since that endpoint is adjacent to the other
endpoint of $e$ (the map is then not injective). Hence the first polynomial in~\eqref{eq:cef} is used for each
nonempty $S$ and the second for $S=\varnothing$.

\emph{Monomials.} Expand the polynomial in $x_u,x_v,b_u,b_v$.
\begin{itemize}
\item For each factor $x_p$ add a distinct inactive leaf at $p$. By~\eqref{eq:tK} this multiplies the contribution
of every faithful map by $x_{\pi(p)}$.
\item For each factor $b_p$ add a labelled active position $z$ adjacent to $p$ and to at least one of $x,y$. Sum
over all three choices of the latter nonempty subset and both choices of adjacency of $z$ to the other endpoint
of $f$. Each vertex of $N_H(\pi(p))\cap B_H(e)$ is the image of $z$ in a faithful map of exactly one of these six
labelled graphs. This gives $Db_p$ choices and adds one active position,
hence an extra factor $D$ in the denominator. The net multiplier is $b_p$.
\item For two such new active positions, sum over both choices of adjacency between them.
The choices of neighbours are ordered and made with replacement. Equal images
occur in the nonadjacent case.
\end{itemize}
The two marked edges are connected either directly (if
$S\ne\varnothing$) or through a new active position (every monomial of the second polynomial contains a factor
$b_p$). Thus every result is a configuration on at most six positions, since we added at most two.

\emph{Example.} In the surviving case, $-4x_ub_v$ gives a leaf at $u$
and a position $z$ adjacent to $v$. The last drawing in Figure~\ref{fig:patterns}
shows one of the six possibilities, with $z$ adjacent to $x$ and to neither
$y$ nor $u$. It is the edge $zv$ that $v$ loses when $xy$ is accepted.

\emph{Normalisation.} For each resulting labelled graph add \emph{half} the monomial coefficient to
the entry of $o$ for its underlying pattern. Thus each of the six outcomes above contributes $-2$ before combining
isomorphic outcomes with their full multiplicities.
To check the factor, suppose there are $a$ new active positions.
The oriented sum for $\frac1{D^2W_2}\sum_ew_eL_H(e;w)$ has denominator
$4D^{2+a}W_2$, whereas~\eqref{eq:tK} has denominator $2D^{2+a}W_2$. Finally subtract $5/2$ from the coefficient
of $K_0$, using $t_{K_0}=1$ from~\ref{r:nonneg}. Collecting the terms yields the $61$ nonzero coefficients in the
statement.
\end{proof}

\subsection{The certificate}

Let $\cP_5$ consist of the patterns with no inactive positions whose active graph
admits a faithful map to $C_5$. These are precisely the patterns of positive density
in the balanced blow-up for even $D$ with unit weights. Indeed all deficits vanish,
projection onto $C_5$ preserves adjacency and non-adjacency, and a faithful map to
$C_5$ lifts by choosing one vertex per part. This blow-up has normalised loss
$5/2$, since accepting any edge destroys all $5D^2/4$ edges of potential two each.
Thus in any bound $\sum_K o_Kt_K\le\sum_K r_Kt_K$ with all $r_K\le0$,
equality on the blow-up forces $r_K=0$ throughout $\cP_5$. The crucial
extra information for Section~\ref{sec:stability} will be a strictly negative coefficient
for every other pattern.

Write the $15{,}453$ distinct degree identities of Lemma~\ref{lem:rows}\ref{r:deg} in the form
$\sum_K E_{i,K}t_K=0$, $i\in I$, taking the original term with coefficient $+1$
and subtracting the extension terms. For each of the $207$ lists of flags in~\cite{data}, indexed by $j\in J$,
write $M_j(t)=\sum_K t_K M_j^{(K)}$ for the matrix of Lemma~\ref{lem:rows}\ref{r:psd}. Thus
the $(a,b)$ entry of $M_j^{(K)}$ is the number of gluings of the flags
$a,b$ of the list that are isomorphic to $K$. For symmetric matrices of the same size we use
$\langle Q,M\rangle=\sum_{a,b}Q_{ab}M_{ab}$.

\begin{claim}[Certificate]\label{claim:cert}
Let $c_0=2.998\cdot10^{-4}$. There are rational numbers $y_i$, $i\in I$, and positive semidefinite
rational matrices $Q_j$, $j\in J$, such that for every pattern $K$,
\[
o_K=\sum_{i\in I}y_iE_{i,K}-\sum_{j\in J}\bigl\langle Q_j,M_j^{(K)}\bigr\rangle+r_K ,
\qquad\text{where } r_K=0\text{ for }K\in\cP_5\text{ and } r_K\le-c_0\text{ for }K\notin\cP_5 .
\]
\end{claim}

Each $Q_j$ is supplied as $\sum_h\lambda_{jh}v_{jh}v_{jh}^{\top}$ with
$\lambda_{jh}\in\mathbb Q_{\ge0}$ and integer column vectors $v_{jh}$, so its positive semidefiniteness
is immediate. Claim~\ref{claim:cert} is the computer-verified part of the proof. The
archive~\cite{data} provides two programs for checking the identity
in exact rational arithmetic on all $47{,}903$ patterns.
Appendix~\ref{app:verify} gives the sizes involved and instructions for running
the programs, and describes a Lean formalization~\cite{lean}.

\begin{proposition}[Main inequality with slack]\label{prop:slack}
For every weighted host $(H,w,D)$,
\[
\sum_{e\in E(H)}w_e\,L_H(e;w)\ \le\ \Bigl(\frac52-c_0\sum_{K\notin\cP_5}t_K(H,w,D)\Bigr)D^2\sum_{e\in E(H)}w_e^2 .
\]
\end{proposition}
\begin{proof}
Multiply the certificate identity by $t_K$ and sum. The degree identities
cancel the first sum, while for each $j$
\[
 \sum_K t_K\langle Q_j,M_j^{(K)}\rangle
 =\sum_h\lambda_{jh}v_{jh}^{\top}M_j(t)v_{jh}\ge0
\]
by Lemma~\ref{lem:rows}\ref{r:psd}. Thus $\sum_Ko_Kt_K\le\sum_Kr_Kt_K
\le-c_0\sum_{K\notin\cP_5}t_K$ by nonnegativity, giving the bound
by Lemma~\ref{lem:rows}\ref{r:obj}.
\end{proof}

Dropping the saving gives~\eqref{eq:losshyp} with $\Lambda=5/2$ on every
induced subgraph, also trivially for zero weights.

\begin{proof}[Proof of Theorem~\ref{thm:frac}]
Set $D=\Delta(G)$. By linear programming duality $\chi'_{s,f}(G)$ is the maximum of
$w(E(G))$ over $w\ge0$ with $w(M)\le1$ for each induced matching $M$.
Taking $\Lambda=5/2$ and $H=G$
in~\eqref{eq:capture} yields $w(E(G))\le\tfrac54D^2\,\E w(M_\infty)\le\tfrac54D^2$
for every such $w$, since $M_\infty$ is an induced matching.
The indicator of any set of pairwise conflicting edges is feasible.
\end{proof}

% =====================================================================================
\section{From the loss inequality to local rules}\label{sec:samplers}
% =====================================================================================

Here and in Section~\ref{sec:rounding} we prove the following implication, with $N=D^2$.

\begin{proposition}\label{prop:interface}
For all $\Lambda>0$ and $\eps>0$ there is $D_0$ such that the following holds for every $D\ge D_0$. If
$G$ is a graph with $\Delta(G)\le D$ that satisfies the loss inequality with constant $\Lambda$
\textup{(Definition~\ref{def:LI})}, then $\chis(G)\le(\Lambda/2+\eps)N$.
\end{proposition}

Put $X=L(G)^2$. Then $\Delta(X)\le2N$, since the edges conflicting
with $e$ meet $B_G(e)$, a set of size at most $2D$. We regard edges of $G$
as vertices of $X$ and induced matchings as independent sets.
By~\eqref{eq:capture} we can capture a fraction $2/(\Lambda N)$ of
any weighting in expectation. To approach this fraction at every vertex
and then round, we need independent sets sampled using sparse, local randomness.
In the greedy process all positive-weight edges eventually ring and a long
chain of earlier decisions can affect a single edge. We address both problems here.

\begin{definition}\label{def:rule}
A \emph{local rule} of radius $L\ge1$ on $X$ works as follows on any
\emph{allowed set} $Y\subseteq V(X)$. Independently activate each $v\in Y$
with probability $\alpha_v$. Write $S$ for the set of active vertices.
Give them independent random
marks $\omega_v$ with prescribed laws $\mu_v$, independent of the activations.
Neither $\alpha_v$ nor $\mu_v$ depends on $Y$.
A fixed measurable function $\out(S,\omega)$ of the marked set must satisfy
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item\label{R1} for every input the output is an independent subset of $S$,
\item\label{R2} membership of $v$ in the output depends only on the ball
$B_S(v,L)$ of radius $L$ in $X[S]$ and the marks there. The ball is empty if $v\notin S$.
\end{enumerate}
The \emph{output probability} of $v$ is its probability of membership.
\end{definition}

The ball in \ref{R2} uses only active paths. This distinction matters in Section~\ref{sec:rounding}.
We may \emph{accelerate} a rule by multiplying all activation probabilities
by the same factor, provided they stay at most one. We may also \emph{thin} the
output by keeping each selected vertex with a prescribed probability, using
an extra independent coin in its mark. This multiplies its output probability
by that factor. Both operations preserve \ref{R1} and \ref{R2}.

\begin{lemma}[Samplers]\label{lem:samplers}
Let $\Lambda>0$ and $K>\Lambda/2$. There are positive integers $k,L$ and a constant
$A>0$, depending only on $\Lambda$ and $K$, such that the
following holds for every $D$ with $N=D^2\ge A$. Let $G$ be a graph with $\Delta(G)\le D$ that
satisfies the loss inequality with constant $\Lambda$.
Then there are $k$ local rules of radius $L+1$ on $X=L(G)^2$, with activation probabilities at most $A/N$,
such that for every $v\in V(X)$ the mean of the $k$ output probabilities of $v$ on $V(X)$ is exactly
$1/(KN)$.
\end{lemma}

\begin{proposition}[Rounding]\label{prop:rounding}
Fix $C_1,K,A>0$ and positive integers $k,L$. For every $\eps>0$ there is $N_0$ such that the following holds for all
$N\ge N_0$. Let $X$ be a graph of maximum degree at most $C_1N$, and suppose that there are $k$ local rules of
radius $L$ on $X$, with activation probabilities at most $A/N$, such that for every vertex the mean of its
$k$ output probabilities on $V(X)$ is exactly $1/(KN)$. Then $\chi(X)\le(K+\eps)N$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:interface} given the two statements]
Take $K=\Lambda/2+\eps/2$. For all sufficiently large $D$, the rules of
Lemma~\ref{lem:samplers} satisfy Proposition~\ref{prop:rounding} with
$C_1=2$, radius $L+1$ and error $\eps/2$. Hence $\chis(G)=\chi(X)\le(K+\eps/2)N$.
\end{proof}

\subsection{Proof of the sampler lemma}
Our goal is an output probability of at least $1/(KN)$ at \emph{each}
vertex, on average over the rules. We first aim for this on average over
vertices with arbitrary positive weights $w_v$. A fixed point will both choose weights
concentrated on vertices of low output probability and slow down clocks with
high acceptance probabilities. Here \emph{acceptance} refers to the greedy
process in one weight range. A vertex may still be discarded after acceptance
to enforce locality or prevent conflicts between ranges.

Choose $\delta\in(0,1)$ small enough that
\begin{equation}\label{eq:gamma}
 \gamma=\frac{2(1-\delta)^2}{\Lambda+\delta}-\delta>\frac1K,
\end{equation}
possible since $2/\Lambda>1/K$. There are two multiplicative losses, from
separating the weight ranges and from resolving conflicts. A finite deadline
increases the denominator by at most $\delta$, and enforcing locality costs
at most $\delta/N$ per vertex. We will cap acceptance probabilities at
$C/N$ with $C=2/\Lambda$. Choose the remaining constants in order as follows.
\[
\begin{array}{c|l|l}
 &\text{requirement}&\text{error controlled}\\ \hline
 M>1 & 2C/M\le\delta & \text{conflicts between bins}\\
 k\ge4 & 2/k\le\delta & \text{weight lost between bins}\\
 T>0 &12M^{k-1}/T\le\delta &\text{potential left at the deadline}\\
 L\ge1 &T(2T)^L/(L+1)!\le\delta &\text{long chains of decisions}
\end{array}
\]
Take $k,L$ integral. The factorial makes the last choice possible for fixed $T$.

\subsubsection*{Bins of comparable weights}
We want clocks of rate at most $1/N$, stopped at time $T$. With one common
scaling of the weights, small weights might hardly ever get a turn. Instead
we scale separately in bins on the $\log_M w$ axis, leaving gaps so that
conflicts between bins can be resolved cheaply.

For each integer $i$ use the bin $[i,i+k-1]$ in shift $j=i\bmod k$,
where $0\le j<k$. Taper the weights continuously to zero at the ends
for the fixed point argument. For $y_v=\log_M w_v$ put
\[
 \theta(t)=\bigl(\min\{1,t,k-1-t\}\bigr)_+,\qquad
 a_{iv}=w_v\theta(y_v-i),\qquad U_i=M^{i+k-1}.
\]
A vertex lies in bin $i$ if $a_{iv}>0$. There $a_{iv}\le w_v\le U_i\le M^{k-1}w_v$.
In a fixed shift, successive bins start $k$ units apart. Thus each vertex
lies in at most one bin, and the unit gap means that weights in different
bins of that shift differ by a factor of at least $M$.
Moreover
\begin{equation}\label{eq:taper}
 \sum_{i\in\mathbb Z}a_{iv}=(k-2)w_v\ge (1-\delta)kw_v .
\end{equation}
See Figure~\ref{fig:bins}. Indeed, if $t$ is the fractional part of $y_v$, the only possibly nonzero factors
are $\theta(t),\ldots,\theta(t+k-2)$, namely $t$, then $k-3$ ones, then $1-t$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.98cm,y=.64cm,font=\footnotesize]
  \foreach \j in {0,1,2}{
    \begin{scope}[shift={(0,{-1.7*\j})}]
    \draw[->,black!55] (-.3,0)--(12.5,0);
    \node[anchor=east] at (-.5,.45) {shift $\j$};
    \begin{scope}
    \clip (-.3,-.1) rectangle (12.4,1.1);
    \foreach \l in {-6,0,6,12}{
      \draw[blue!65!black,thick,fill=blue!7] (\j+\l,0)--++(1,1)--++(3,0)--++(1,-1);
    }
    \end{scope}
    \end{scope}
  }
  \node[anchor=west] at (12.5,-3.4) {$\log_Mw$};
  \foreach \t in {0,...,12}{ \draw[black!55] (\t,-3.4)--(\t,-3.52); }
  \foreach \t in {0,6,12}{ \node[font=\scriptsize,below] at (\t,-3.5) {$\t$}; }
  \draw[<->] (5,1.4)--node[above]{gap} (6,1.4);
  \draw[<->] (6,1.4)--node[above]{$k=6$} (12,1.4);
  \draw[red!70!black,dashed,thick] (5.4,1.1)--(5.4,-3.8) node[below] {$y_v$};
  \foreach \row/\height/\lab in {0/0/0,1/.6/{0.6},2/1/1}{
   \fill[red!70!black] (5.4,\height-1.7*\row) circle[radius=1.5pt]
     node[right=3pt,black,fill=white,inner sep=1pt] {$\lab$};
  }
\end{tikzpicture}
\caption{The taper functions of the bins in three of the six shifts for $k=6$.
At $y_v=5.4$ the taper factors in shifts $0,\dots,5$ are $0,0.6,1,1,1,0.4$,
with sum $k-2$.}\label{fig:bins}
\end{figure}

\subsubsection*{One rule for each shift}
Fix $j$ and choose slow-down factors $\kappa_{j,v}\in[0,1]$. In each bin $i$
of this shift use the greedy process of Section~\ref{sec:process} on $G$ with weights and rates
\[
 g_v=\kappa_{j,v}a_{iv},\qquad r_v=\frac{g_v}{NU_i}\le\frac1N.
\]
Clocks are independent, including between bins. Outside this bin $g_v=0$ for
this process. Write $p_{j,v}$ for the probability of acceptance by time $T$
in the vertex's own bin, zero if it has none.

To run this as a local rule, activate $v$ with probability
$1-e^{-r_vT}\le T/N$ in its bin and use as mark the ringing time conditional
on ringing by $T$, independently for all activations. A vertex with no bin or rate zero is never active
and gets a constant mark. The output function must be defined on all inputs. It discards such
vertices should they occur, and breaks ties between times by a fixed vertex order.
On the remaining active vertices it does the following.
\begin{enumerate}[label=\arabic*.]
\item Within each bin separately, visit vertices in time order and accept
a vertex unless it has an earlier accepted neighbour in that bin.
\item Keep as candidates only those accepted vertices from which there is
no path of $L$ edges in the active graph of that bin along which times
(with ties broken) strictly decrease.
\item Output each candidate with no candidate neighbour in a higher bin.
\end{enumerate}
The decisions are measurable by finite comparisons. Step~1 already prevents conflicts in the
same bin. Step~3 eliminates conflicts between bins, so \ref{R1} holds.

Step~2 is there to make Step~1 local. Whether $v$ is accepted depends on its earlier
neighbours in its bin, whose acceptance depends on their earlier neighbours, and so on.
Every such chain of dependence follows a path with decreasing times. To test candidacy at $v$,
the active ball of radius $L$ therefore suffices. It detects any disqualifying path from $v$,
and if there is none then all chains from $v$ have fewer than $L$ edges and stay inside the ball.
Step~3 tests candidacy at $v$ and at its active neighbours, which gives \ref{R2} with radius $L+1$.

\subsubsection*{Choosing all clocks at once}
From now on the allowed set is $V(X)$. Thus Step~1 has exactly the law used
to define $p_{j,v}$. Write $\bar p_v$ for the mean over shifts of the
\emph{output} probabilities after Step~3. We seek two properties,
\begin{align}
 p_{j,v}&\le C/N,\quad\text{with equality if }\kappa_{j,v}<1,\label{eq:cap}\\
 \bar p_v&\ge p_0:=1/(KN).\label{eq:target}
\end{align}
The cap bounds the loss from conflicts between bins. The equality clause
will let us recover the weight removed by slowing clocks.

Suppose $n=|V(X)|>0$, the empty case being immediate. Fix
$0<\vartheta<1$ with $\vartheta C<\gamma-1/K$. For $z$ in the probability
simplex on $V(X)$ set $w_v=\vartheta/n+(1-\vartheta)z_v$. Consider the map
on the product of this simplex and the cube of all slow-down factors given by
\[
 d_v=(p_0-\bar p_v)_+,\qquad z'_v=\frac{z_v+d_v}{1+\sum_u d_u},\qquad
 \kappa'_{j,v}=\bigl[\,\kappa_{j,v}+1-Np_{j,v}/C\,\bigr]_{[0,1]},
\]
where brackets clip to the indicated interval. Thus a shortfall increases
a vertex's share before renormalisation, while acceptance above the cap
slows its clock.

This self-map is continuous. Since $\vartheta/n\le w_v\le1$, only finitely
many bins are relevant. Give \emph{every} vertex a clock in each of them,
using rate zero outside the bin. The taper makes each rate continuous.
A clock of rate $r$ stopped at $T$ has density $re^{-rt}$ on $[0,T]$
and mass $e^{-rT}$ at infinity, so varies continuously in total variation
even at zero. So does their finite product. Acceptance and output are
fixed events of these times, ignoring infinite times and processing each
bin separately before comparing candidates. Thus all $p_{j,v}$ and $\bar p_v$ are
continuous functions of $(z,\kappa)$, even when a weight crosses a bin boundary.

The domain is nonempty, compact and convex, so Brouwer's theorem gives
a fixed point. There $\kappa_{j,v}=0$ is impossible,
since then $p_{j,v}=0$ and the update gives $1$. An interior fixed coordinate
requires equality in~\eqref{eq:cap}, and a coordinate fixed at $1$ requires
the stated upper bound. We now show that the cap forces a high average,
\begin{equation}\label{eq:gain}
 \sum_v w_v\bar p_v\ge\frac{\gamma}{N}\sum_v w_v .
\end{equation}

\subsubsection*{Weight accepted in a bin}
Fix bin $i$ in shift $j$, abbreviate $p_v=p_{j,v}$ and sum only over
vertices in that bin. Let $H_T$ be the graph remaining in its process.
Apply the drift lemma to $G$ with the weights $g$ and $c=1/(NU_i)$.
Since $v$ is accepted with probability $p_v$, the expected accepted weight is
$\sum_vg_vp_v$, and with~\eqref{eq:Pbounds} we get
\[
 2\sum_v g_v\le P_G(g)\le\Lambda N\sum_v g_vp_v+\E P_{H_T}(g).
\]
By~\eqref{eq:survive} with $r_v=g_v/(NU_i)$, $g_v\Prob(v\in E(H_T))\le NU_i p_v/T$. Hence,
using~\eqref{eq:Pbounds} again and then $U_i\le M^{k-1}w_v$,
\[
 \E P_{H_T}(g)\le\frac{12NU_i}{T}\sum_v p_v
 \le\frac{12M^{k-1}N}{T}\sum_v w_vp_v\le\delta N\sum_v w_vp_v .
\]
The point of the cap is the identity
\[
 2(a_{iv}-g_v)=\Lambda Np_v(a_{iv}-g_v).
\]
Indeed, either $a_{iv}=g_v$ or $\kappa_{j,v}<1$, in which case
$\Lambda Np_v=\Lambda C=2$. Add this identity over the bin to the
drift bound, keeping the process fixed. The residual estimate and
$a_{iv}\le w_v$ now give
\begin{equation}\label{eq:bin}
 2\sum_v a_{iv}\le \Lambda N\sum_v a_{iv}p_v+\delta N\sum_v w_vp_v
 \le(\Lambda+\delta)N\sum_v w_v p_v .
\end{equation}

\subsubsection*{Weight lost after acceptance}
In shift $j$ put $B_j=\sum_v w_vp_{j,v}$, summing over all vertices.
Step~2 costs at most $\delta\sum_v w_v/N$ in expectation. Indeed, for a fixed path
of $L$ edges in a bin, the joint density of its $L+1$ ringing times on
$[0,T]^{L+1}$ is at most $N^{-(L+1)}$. Decreasing order takes a fraction
$1/(L+1)!$ of this volume. With at most $(2N)^L$ paths from any vertex,
the probability it is discarded here is at most
$T(2T)^L/((L+1)!\,N)\le\delta/N$.

In Step~3 charge a discarded $v$ to a candidate neighbour $u$ in a higher bin.
For each fixed such pair of neighbours, both must be accepted in Step~1
for a charge to occur. Those events are independent across bins. Also
$w_v\le w_u/M$ and
$p_{j,v}\le C/N$. Summing over all possible charges bounds the expected
loss by
\[
 \sum_u p_{j,u}\!\!\sum_{\substack{v\sim u\\\text{in lower bins}}} w_v p_{j,v}
 \le\sum_u p_{j,u}\cdot2N\frac{w_u}{M}\frac CN\le\delta B_j .
\]
Sum~\eqref{eq:bin} over bins. Each vertex belongs to at most one bin
per shift, so by~\eqref{eq:taper}
\[
 (\Lambda+\delta)N\sum_j B_j\ge 2\sum_{i,v}a_{iv}
 \ge 2(1-\delta)k\sum_v w_v.
\]
In shift $j$ the output probability of $v$ is $p_{j,v}$ less the probabilities of
being discarded in Steps~2 and~3. Subtracting the two losses and averaging over shifts gives
\[
 \sum_v w_v\bar p_v\ge (1-\delta)\frac1k\sum_j B_j-\frac\delta N\sum_v w_v
 \ge\frac{\gamma}{N}\sum_v w_v
\]
by~\eqref{eq:gamma}, proving~\eqref{eq:gain}.

\subsubsection*{From the average to every vertex}
If $\sum_u d_u>0$ then at our fixed point $z_v=d_v/\sum_u d_u$,
supported on vertices with $\bar p_v<p_0$. Since output requires acceptance,
$\bar p_v\le C/N$ everywhere. Hence
\[
 \sum_v w_v\bar p_v\le\vartheta C/N+(1-\vartheta)p_0<\gamma/N,
\]
contrary to~\eqref{eq:gain} since $\sum_v w_v=1$. This proves~\eqref{eq:target}.
Thin each rule at $v$ by the factor $p_0/\bar p_v$ to obtain exact equality.
Taking $A=T$ proves Lemma~\ref{lem:samplers}. \qed

% =====================================================================================
\section{Rounding with local rules}\label{sec:rounding}
% =====================================================================================

We prove Proposition~\ref{prop:rounding}. If we used $\lceil KN\rceil$
independent colours at once, dividing them evenly among the rules up to
rounding, each vertex would be missed with probability about $e^{-1}$.
Instead we use a small fraction of the colours per round, following
Kahn~\cite{Kahn}. If each vertex survived a round independently with
probability $q$, multiplying activation probabilities by $1/q$ would
exactly restore the law of the active set. A surviving vertex would then
have $1/q$ times its previous chance of selection. We show that nearly
independent survival on bounded sets suffices.

\subsection{Set-up}
Fix $C_1,K,A,k,L$ and $\eps>0$, and let $X$ and the $k$ rules be as in Proposition~\ref{prop:rounding}.

\smallskip\noindent\emph{The schedule.}
Choose $h>0$, put $q=e^{-h}$ and choose an integer $J\ge1$ such that
\begin{equation}\label{eq:hJ}
 \frac{Kh}{1-q}<K+\frac\eps3,\qquad C_1 q^J<\frac\eps3 .
\end{equation}
First use $(1-e^{-h})/h\to1$ as $h\to0$, then take $J$ large.
In round $j$ we want a selection probability near $1/(Kq^jN)$ per
colour on average. Using about $hKq^jN$ fresh colours should then leave
a fraction $e^{-h}=q$ uncovered. Round up to a multiple of $k$ so the
rules can be used equally often. Put
\[
 a=Aq^{-J},\qquad b_j=k\Bigl\lceil\frac{hKq^jN}{k}\Bigr\rceil\quad(0\le j<J).
\]
For $0\le j\le J$, the \emph{stage $j$ rules} are the original rules accelerated by $q^{-j}$. Their activation
probabilities are at most $a/N$. We assume $N\ge a$, so that they are at most one. For $W\subseteq V(X)$ write
$p_{j,v}(W)$ for the mean of the $k$ output probabilities of $v$ on the allowed set $W$ under the stage $j$ rules.
By hypothesis $Np_{0,v}(V(X))=1/K$ for every $v$. Figure~\ref{fig:schedule} summarises the plan.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.55cm,y=.62cm,font=\scriptsize]
  \draw[black!55] (-.1,0)--(7.0,0);
  \foreach \j/\hh/\lab in {0/2.4/{hKN},1/1.8/{hKqN},2/1.35/{hKq^2N},3/1.01/{hKq^3N}}{
     \draw[fill=blue!8,draw=blue!65!black,thick] (\j+.12,0) rectangle (\j+.88,\hh);
     \node at (\j+.5,\hh+.38) {$\lab$};
  }
  \node at (4.6,.5) {$\cdots$};
  \draw[fill=black!20,thick] (5.72,0) rectangle (6.48,.45);
  \node at (6.1,.85) {$\le(C_1q^J+\tfrac\eps6)N+1$};
  \node[anchor=east] at (-.25,1.2) {colours used};
  \foreach \j in {0,1,2,3}{ \node at (\j+.5,-.5) {round $\j$}; }
  \node at (4.6,-.5) {$\cdots$};
  \node at (6.1,-.5) {greedy};
  \node[anchor=east] at (-.25,-1.35) {fraction still uncovered};
  \foreach \j/\t in {0/1,1/q,2/q^2,3/q^3}{ \node at (\j+.5,-1.35) {$\t$}; }
  \node at (6.1,-1.35) {$q^J$};
  \node[anchor=east] at (-.25,-2.2) {activation multiplied by};
  \foreach \j/\t in {0/1,1/q^{-1},2/q^{-2},3/q^{-3}}{ \node at (\j+.5,-2.2) {$\t$}; }
  \node[anchor=east] at (-.25,-3.05) {$N\cdot{}$mean selection probability};
  \foreach \j/\t in {0/{1/K},1/{1/(Kq)},2/{1/(Kq^2)},3/{1/(Kq^3)}}{ \node at (\j+.5,-3.05) {$\t$}; }
\end{tikzpicture}
\caption{The schedule, up to rounding and small errors. In round $j$ a vertex is selected by one colour with
probability about $1/(Kq^jN)$, so $hKq^jN$ colours leave it uncovered with probability about $e^{-h}=q$.
The colours form a geometric series with sum at most $hKN/(1-q)$, close to $KN$ for small $h$.
After $J$ rounds the uncovered graph has small degree and is coloured greedily.}\label{fig:schedule}
\end{figure}

\smallskip\noindent\emph{Errors.} From now on $h,J$ are fixed together with $C_1,K,A,k,L$. We call
these the \emph{fixed parameters}. The next lemma involves an accuracy $\delta>0$. We write $o(1)$ for any
quantity whose absolute value is at most $\psi(N,\delta)$, where $\psi$ is a function determined by the fixed
parameters with $\psi(N,\delta)\to0$ as $N\to\infty$ and $\delta\to0$. In $o_m(1)$ the function $\psi$ may also
depend on the integer $m$. In particular these errors are uniform over the graph $X$, the rules, the set $Y$ and
the vertex considered. Constants implied by $O(\cdot)$ depend only on the fixed parameters.

\begin{lemma}[One round]\label{lem:round}
For every $\delta'>0$ there are $\delta>0$ and $N_1$ such that the following holds for all $N\ge N_1$ and all
$0\le j<J$. Let $Y\subseteq V(X)$ be such that
\begin{equation}\label{eq:inv}
 \Bigl|\,Np_{j,v}(Y)-\frac1{Kq^j}\Bigr|\le\delta\qquad\text{for every }v\in Y .
\end{equation}
Then there are $b_j$ pairwise disjoint independent sets of $X$ contained in $Y$ such that the set $Y'$ of the
vertices of $Y$ that they do not cover satisfies, for every $v\in Y'$,
\begin{equation}\label{eq:inv-next}
 |N_X(v)\cap Y'|\le q\,|N_X(v)\cap Y|+\delta'N,\qquad
 \Bigl|\,Np_{j+1,v}(Y')-\frac1{Kq^{j+1}}\Bigr|\le\delta' .
\end{equation}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:rounding} from Lemma~\ref{lem:round}]
Put $\delta_J=\eps/(6J)$ and, for $j=J-1,\dots,0$, let $\delta_j\le\delta_{j+1}$ be a value of $\delta$ given by
Lemma~\ref{lem:round} for $\delta'=\delta_{j+1}$, decreasing it if necessary.
Take $N$ above all $J$ resulting thresholds. Start with $Y_0=V(X)$,
which satisfies~\eqref{eq:inv} for $j=0$ with $\delta=0$. For $j=0,\dots,J-1$ apply Lemma~\ref{lem:round} to
$Y=Y_j$ with $\delta'=\delta_{j+1}$, use $b_j$ fresh colours for the independent sets, and let $Y_{j+1}=Y'$.
By~\eqref{eq:inv-next}, $Y_{j+1}$ satisfies~\eqref{eq:inv} for $j+1$ with $\delta=\delta_{j+1}$, and every
$v\in Y_{j+1}$ has $|N_X(v)\cap Y_{j+1}|\le q|N_X(v)\cap Y_j|+\delta_JN$. Hence $X[Y_J]$ has maximum degree at
most $(C_1q^J+J\delta_J)N$ and can be coloured greedily with at most $(C_1q^J+J\delta_J)N+1$ further colours.
The total number of colours is at most
\[
 \sum_{j=0}^{J-1}\bigl(hKq^jN+k\bigr)+\bigl(C_1q^J+J\delta_J\bigr)N+1
 \le\Bigl(\frac{Kh}{1-q}+C_1q^J+\frac\eps6\Bigr)N+Jk+1\le(K+\eps)N
\]
by~\eqref{eq:hJ}, once $N\ge6(Jk+1)/\eps$.
\end{proof}

\subsection{Proof of the one-round lemma}
Fix $j<J$ and $Y$ satisfying~\eqref{eq:inv}, and write $b=b_j$.

\smallskip\noindent\emph{The random experiment.}
Take $b$ colours and assign each of the $k$ rules to $b/k$ of them. For each colour $c$ run its rule at stage
$j$ on the allowed set $Y$, independently for different colours, and let $O_c$ be its output. Let
\[
 U=Y\setminus\bigcup_cO_c
\]
be the set of vertices selected by no colour. Giving each vertex of $\bigcup_cO_c$ the first colour that
selected it yields $b$ disjoint independent sets, by~\ref{R1}, which cover $Y\setminus U$. We shall show that
with positive probability $Y'=U$ satisfies~\eqref{eq:inv-next}, with errors tending uniformly to zero.

\subsubsection*{Survival on bounded sets}
\emph{For every fixed $m$, every $S\subseteq Y$ with $|S|\le m$ and every $B\subseteq S$,}
\begin{equation}\label{eq:local-indep}
 \Prob(U\cap S=B)=q^{|B|}(1-q)^{|S|-|B|}+o_m(1).
\end{equation}
Write $p_{c,v}=\Prob(v\in O_c)\le a/N$. Two distinct vertices are both selected by the colour $c$ with
probability at most $(a/N)^2$, since both must be activated. The first two
inclusion--exclusion bounds therefore give
\[
 \Prob(O_c\cap S=\varnothing)=1-\sum_{v\in S}p_{c,v}+O_{m}(N^{-2}).
\]
By the independence of the colours and $\log(1-x)=-x+O(x^2)$,
\[
 \log\Prob(S\subseteq U)
 =-\sum_{v\in S}\sum_{c}p_{c,v}+O_{m}(b/N^2)
 =-b\sum_{v\in S}p_{j,v}(Y)+O_m(1/N),
\]
because each rule is used by $b/k$ colours. Since $b=hKq^jN+O(1)$, the hypothesis~\eqref{eq:inv} gives
$b\,p_{j,v}(Y)=h+O(\delta+1/N)$. Thus $\Prob(S\subseteq U)=q^{|S|}+o_m(1)$, and the same holds for every subset of $S$.
Inclusion--exclusion over the sets $B'$ with $B\subseteq B'\subseteq S$ gives~\eqref{eq:local-indep}.

\subsubsection*{How many survival decisions matter?}
For $v\in Y$ and $W\subseteq Y$ put
\[
 d_v(W)=\frac{|N_X(v)\cap W|}{N},\qquad
 f_v(W)=N p_{j+1,v}(W\cup\{v\}).
\]
We force $v$ into the allowed set so that no conditioning on its survival
is needed. For $v\in U$ we have $f_v(U)=Np_{j+1,v}(U)$.

Each of $F=d_v,f_v$ can be written as an expectation over an auxiliary
experiment independent of this round,
\begin{equation}\label{eq:queries}
 F(W)=\E H(W\cap Q),\qquad
 0\le H\le B,\quad \E|Q|=O(1),\quad \Prob(u\in Q)=O(1/N).
\end{equation}
Here $H$ is a random function, $B$ a fixed constant, and $Q\subseteq Y$
lies within distance $L$ of $v$. The mean size of $Q$ will control the
expectation and its inclusion probabilities will control concentration.

For $d_v$, put the neighbours of $v$ in $Y$ into separate slots among
$s=\lceil C_1N\rceil$ slots and draw one slot uniformly. Let $Q$ consist
of its contents (possibly empty) and return $s/N$ if $W$ contains the
drawn vertex, zero otherwise. This gives expectation $|N_X(v)\cap W|/N$,
and any given vertex is drawn with probability at most $1/s$.

For $f_v$, pick a rule uniformly. Run its stage $j+1$ activations on $Y$,
forcing $v$ active, and draw all marks as usual. Let $S'$ be this active set
and put $Q=B_{S'}(v,L)\setminus\{v\}$. Return $N\alpha_v q^{-(j+1)}$ if the
rule outputs $v$ on restricting the marked set to $W\cup\{v\}$, zero otherwise.
This gives the required expectation, since output requires activation and
$\alpha_v q^{-(j+1)}$ is the actual activation probability. The return is
at most $a$, and by \ref{R2} depends on $W$ only through $W\cap Q$.
Indeed every active path of length at most $L$ from $v$ after restriction
was already present before restriction, so all these paths can be recovered
from $Q\cap W$ and $v$ (Figure~\ref{fig:ball}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \foreach \j in {0,1}{
    \begin{scope}[shift={({7.3*\j},0)}]
    \coordinate (v) at (0,0);
    \coordinate (a) at (1.55,.65);
    \coordinate (b) at (3.1,.65);
    \coordinate (c) at (1.55,-.65);
    \coordinate (d) at (3.1,-.65);
    \coordinate (e) at (4.65,-.65);
    \draw[black!45] (v)--(a)--(b) (v)--(c)--(d)--(e);
    \draw[blue!70!black,thick] (v)--(c)--(d);
    \ifnum\j=0
      \draw[blue!70!black,thick] (v)--(a)--(b);
      \node[act,label=above:$a$] at (a) {};
      \node at (2.25,-1.62) {$Q=\{a,b,c,d\}$};
    \else
      \node[inact,label=above:$a$] at (a) {};
      \node at (2.25,-1.62) {after removing $a$};
    \fi
    \node[act,label=left:$v$] at (v) {};
    \node[act,label=above:$b$] at (b) {};
    \node[act,label=below:$c$] at (c) {};
    \node[act,label=below:$d$] at (d) {};
    \node[act,label=below:$e$] at (e) {};
    \end{scope}
  }
\end{tikzpicture}
\caption{The active ball of radius two around $v$ is drawn in blue.
Removing $a$ (hollow) puts $b$ out of reach even if $b$ survives. The more distant
$e$ cannot affect the decision under any restriction.}\label{fig:ball}
\end{figure}

Each simple path
of length $\ell$ from $v$ in $X[Y]$ is active with probability at most $(a/N)^\ell$.
There are at most $(C_1N)^\ell$ such paths, at most $(C_1N)^{\ell-1}$
to a specified $u\ne v$. Summing these path bounds gives
\[
 \E|Q|\le\sum_{\ell=1}^L(C_1a)^\ell,\qquad
 \Prob(u\in Q)\le\frac{a}{N}\sum_{\ell=1}^L(C_1a)^{\ell-1},
\]
as required in~\eqref{eq:queries}.

\subsubsection*{Compensation by acceleration}
Let $U^*$ retain the vertices of $Y$ independently with probability $q$,
independently of the auxiliary experiment. For either statistic and each fixed $m$,
\[
 |\E F(U)-\E F(U^*)|\le B\bigl(2^m o_m(1)+\Prob(|Q|>m)\bigr).
\]
Indeed, fix the auxiliary data. When $|Q|\le m$, apply~\eqref{eq:local-indep}
to the at most $2^m$ possible intersections. The probability of a larger
set is $O(1/m)$ by Markov's inequality. Thus the difference on the left
is $o(1)$ by first fixing $m$ large, then taking $N$ large and $\delta$ small.

For $d_v$ independent retention gives $q\,d_v(Y)$ in expectation.
For $f_v$, conditional on the chosen rule, each $u\ne v$ now appears with
probability $q\alpha_u q^{-(j+1)}=\alpha_u q^{-j}$, independently, with
unchanged marks. Thus we have exactly the stage $j$ experiment with
$v$ forced active, but with the return multiplied by $1/q$. Consequently
\begin{equation}\label{eq:mean-next}
 \E d_v(U)=q\,d_v(Y)+o(1),\qquad
 \E f_v(U)=Np_{j,v}(Y)/q+o(1)=1/(Kq^{j+1})+o(1).
\end{equation}

\subsubsection*{Concentration}
For either statistic set $\omega_u=BN\Prob(u\in Q)$. By~\eqref{eq:queries}
these weights vanish beyond distance $L$ and
\begin{equation}\label{eq:influence}
 |F(W)-F(W')|\le\frac1N\sum_{u\in W\triangle W'}\omega_u,\qquad
 \omega_u=O(1),\qquad \sum_u\omega_u=BN\E|Q|=O(N).
\end{equation}
Indeed the same auxiliary data give identical returns unless $Q$ meets
$W\triangle W'$.

Now expose one colour at a time. Write $\omega(O)=\sum_{u\in O}\omega_u$. The weight $\omega(O_c)$ has a bounded
exponential moment. The set $O_c$ is contained in the active set of the colour $c$, so the independence
of the activations and~\eqref{eq:influence} give
\[
 \E\, e^{\omega(O_c)}
 \le\prod_{u\in Y}\bigl(1+(a/N)(e^{\omega_u}-1)\bigr)
 \le\exp\Bigl(\frac aN\sum_u(e^{\omega_u}-1)\Bigr)=O(1).
\]
Here $e^{\omega_u}-1=O(\omega_u)$ since the weights are bounded.
For this step only, replace each $O_c$ with $\omega(O_c)>\log^2N$ by the empty set, and denote the resulting
uncovered set by $\widetilde U$. By Markov's inequality and a union bound $\Prob(\widetilde U\ne U)=O(b e^{-\log^2 N})$, and
therefore $|\E F(\widetilde U)-\E F(U)|=O(b e^{-\log^2 N})<N^{-1/4}/2$ for large $N$. The modified sets are
independent, and replacing one of them changes $\widetilde U$ only inside the old and the new set, hence changes
$F(\widetilde U)$ by at most $2\log^2 N/N$. McDiarmid's inequality~\cite{McDiarmid} therefore gives
\[
 \Prob\bigl(|F(U)-\E F(U)|>N^{-1/4}\bigr)
 \le O(b e^{-\log^2 N})+
 2\exp\left(-\frac{2(N^{-1/4}/2)^2}{b(2\log^2 N/N)^2}\right) .
\]
Since $b=hKq^jN+O(1)$, the negative exponent has magnitude of order $N^{1/2}/\log^4N$ and the right side is at most $N^{-4L-1}$ for large $N$.

\subsubsection*{All vertices simultaneously}
For $v\in Y$ let $\mathcal E_v$ be the event that $d_v(U)$ or $f_v(U)$ differs from its mean by more than $N^{-1/4}$. Thus
$\Prob(\mathcal E_v)\le2N^{-4L-1}$. By~\eqref{eq:influence}, $\mathcal E_v$ depends only on the membership in $U$
of the vertices within distance $L$ of $v$. By~\ref{R2}, whether a vertex $u$ belongs to $O_c$ is determined by
the activations and marks of the colour $c$ within distance $L$ of $u$. So $\mathcal E_v$ is determined by the
activations and marks within distance $2L$ of $v$. Events centred at distance greater than $4L$ from $v$ thus
use variables disjoint from those of $\mathcal E_v$, and $\mathcal E_v$ is mutually independent of the family of
all these events. At most $\sum_{i=0}^{4L}(C_1N)^i=O(N^{4L})$ vertices lie within distance $4L$ of $v$. Since
$e\cdot2N^{-4L-1}\cdot O(N^{4L})<1$ for large $N$, the Lov\'asz local lemma~\cite{EL} gives an outcome in which
no $\mathcal E_v$ occurs. Take $Y'=U$ in this outcome. By~\eqref{eq:mean-next}, for every $v\in Y'$,
\[
 \frac{|N_X(v)\cap Y'|}{N}=d_v(U)\le q\,d_v(Y)+o(1),\qquad
 Np_{j+1,v}(Y')=f_v(U)=\frac1{Kq^{j+1}}+o(1).
\]
Given $\delta'$, choose $\delta$ and $N_1$ so that both $o(1)$ terms are at most $\delta'$ for $N\ge N_1$. This
proves~\eqref{eq:inv-next} and Lemma~\ref{lem:round}. \qed

% =====================================================================================
\section{Stability}\label{sec:stability}
% =====================================================================================

\begin{definition}\label{def:region}
Let $0<\eta\le1$. Five disjoint vertex sets $P_0,\dots,P_4$, indexed modulo five, form an \emph{$\eta$-region} of a graph $H$ with degree bound
$D$ if
\[
 |P_i|\ge\bigl(\tfrac12-\eta\bigr)D\qquad\text{and}\qquad
 |(P_{i-1}\cup P_{i+1})\setminus N_H(v)|\le\eta D
 \quad\text{for each $i$ and each $v\in P_i$}.
\]
There is no restriction on additional edges.
\end{definition}

Since adding vertices or edges cannot destroy these conditions on fixed sets,
the absence of a region passes to every induced subgraph with the same degree bound.

\begin{lemma}[Stability]\label{lem:stability}
Let $0<\eta\le1$ and $\beta=10^{-8}\eta^2$. Let $H$ be a graph with $\Delta(H)\le D$ that contains no
$\eta$-region. Then every nonnegative weighting $w$ of $E(H)$ satisfies
\[
\sum_ew_eL_H(e;w)\le\Bigl(\frac52-\beta\Bigr)D^2\sum_ew_e^2 .
\]
\end{lemma}

\begin{proof}
Suppose the bound fails for $w$. This gives a weighted host of normalised
loss greater than $5/2-\beta$. By Proposition~\ref{prop:slack},
\begin{equation}\label{eq:epsbound}
 \xi:=\sum_{K\notin\cP_5}t_K<\beta/c_0<10^{-4}\eta^2 .
\end{equation}
We will find a five-cycle around which almost all neighbours have the
right adjacencies. The difficulty is getting a cycle in the first place.
Even a complete bipartite graph with both parts of size $D$ and unit
weights has $\xi=0$, since it projects faithfully onto one edge of $C_5$.
The high loss supplies the extra information we need.

\smallskip\noindent\textbf{Counting convention.}
Use the doubly marked patterns in Figure~\ref{fig:patterns}. Root a
placement at an oriented edge, giving each orientation of $e$ probability
$w_e^2/(2W_2)$. If we add a position next to a specified earlier active
one, draw uniformly from the $D$ neighbours of its image, including
dummy neighbours as in Section~\ref{sec:flag}. All draws use replacement. For a fixed
sequence of such steps the probability of obtaining any labelled
pattern $K$ consistent with the prescribed attachments is $t_K$. Indeed each placement has probability
$w_e^2/(2W_2D^{|V(K)|-2})$, and we check all adjacencies and non-adjacencies
among active positions.

More generally, given a pattern $K$ of positive density with coincident
marks, draw a placement with probability proportional to its squared
mark weight. For a labelled extension $K'$ by $s$ positions keeping
these marks, the expected number of extensions of that placement is
\begin{equation}\label{eq:extensions}
 D^s t_{K'}/t_K .
\end{equation}
This follows by dividing the two weighted placement counts. Each labelled
outcome outside $\cP_5$ costs at most $\xi$ in density, even if several
outcomes give isomorphic patterns.

\smallskip\noindent\textbf{1. High loss forces induced paths.}
For an edge $e=xy$ of $H$ let
\[
g(e)=\frac{|N_H(x)\cap N_H(y)|}{D},\qquad h(e)=\frac{\bigl|\{(a,d):\ axyd\text{ is an induced path of }H\}\bigr|}{D^2}.
\]
Under the random oriented edge law,
\begin{equation}\label{eq:means}
 \E s_H(e)=2t_{K_\wedge},\qquad
 \E g(e)=t_{K_\triangle},\qquad
 \E h(e)=t_{K_P}.
\end{equation}
Indeed the leaf at the first endpoint has probability $x_u$ for orientation $uv$, and the two orientations average to $s_H(e)/2$. The other two
probabilities count a common neighbour and an induced path with middle
edge $xy$, respectively. Faithful maps of a triangle, a four-vertex
path or a five-cycle are injective, since no two nonadjacent positions
in any of them have identical neighbourhoods. The leaf and triangle patterns are outside
$\cP_5$.

Let $N[e]$ consist of all edges meeting $B_H(e)$, namely $e$ and its conflicts.

We claim that
\begin{equation}\label{eq:Ne}
 |N[e]|\le D^2\bigl(1+g(e)+h(e)\bigr)\qquad\text{and}\qquad |N[e]|\le 2D^2 .
\end{equation}
The second bound holds because $|B_H(e)|\le2D$. For the first, put
$A_x=N_H(x)\setminus N_H(y)$ and $A_y=N_H(y)\setminus N_H(x)$, so that $B_H(e)$ is the disjoint union of $A_x$,
$A_y$ and $N_H(x)\cap N_H(y)$. Exactly $D^2h(e)$ pairs in $A_x\times A_y$ are nonadjacent. For
$(a,d)\in A_x\times A_y$ the absence of $ad$ forces $a\ne y$ and $d\ne x$. The pairs $ay$ and $xd$ are
nonadjacent by definition, so $axyd$ is an induced path. Conversely, each induced path $axyd$ yields one such
pair. Summing the degrees over $B_H(e)$ counts every edge of $N[e]$ at least once and counts
the $|A_x||A_y|-D^2h(e)$ edges between $A_x$ and $A_y$ twice. Hence
\[
 |N[e]|\le D\bigl(|A_x|+|A_y|+Dg(e)\bigr)-|A_x||A_y|+D^2h(e)
 \le D^2\bigl(1+g(e)+h(e)\bigr),
\]
where the last inequality is $(D-|A_x|)(D-|A_y|)\ge0$.

The contribution of a surviving edge to the potential can only increase, so the loss is at most the total
contribution of the destroyed edges. Write $\Phi_f=\Phi(s_H(f))$. Using
$w_e\cdot w_f\Phi_f\le w_e^2+w_f^2\Phi_f^2/4$ and the symmetry of the relation $f\in N[e]$, we obtain
\[
 \sum_e w_eL_H(e;w)\le\sum_e\sum_{f\in N[e]}w_ew_f\Phi_f
 \le\sum_e w_e^2\, |N[e]|\,\bigl(1+\Phi_e^2/4\bigr).
\]
For $0\le s\le2$ we have $\Phi(s)-2=s+2s^2\le5s$ and $\Phi(s)+2\le14$, so
$1+\Phi(s)^2/4=2+(\Phi(s)-2)(\Phi(s)+2)/4\le 2+35s/2$. Applying the first bound of~\eqref{eq:Ne} to the constant
term and the second to the term in $s$, we get from~\eqref{eq:means}
\[
 \frac{\sum_e w_eL_H(e;w)}{D^2W_2}
 \le \E\big[2+2g(e)+2h(e)+35s_H(e)\big]
 =2+2t_{K_\triangle}+2t_{K_P}+70t_{K_\wedge}
 \le 2+2t_{K_P}+72\xi .
\]
Thus $t_{K_P}>1/4-\beta/2-36\xi>1/5$.

\smallskip\noindent\textbf{2. Closing the path.}
Sample the oriented edge $bc$, then a neighbour $a$ of $b$, counting
dummies as usual. Given these choices let $p$ be the probability that
drawing a neighbour $d$ of $c$ gives an induced path $abcd$ (zero if
$a$ is a dummy). Thus $\E p=t_{K_P}$.

Whenever $p>0$, at least $Dp$ choices of a neighbour $z$ of $a$ are
either dummy or real and outside $N_H(c)$. Indeed all successful $d$ belong to
$N_H(c)\setminus N_H(a)$, so
\[
 Dp\le d_H(c)-|N_H(a)\cap N_H(c)|\le D-|N_H(a)\cap N_H(c)|.
\]
Thus the probability of both a successful $d$ and such a $z$, drawn
independently given $a,b,c$, is at least $\E p^2\ge t_{K_P}^2$ by Cauchy--Schwarz.
If $p=0$ we count the trial as a failure without drawing $z$.

A dummy gives a leaf at $a$. Otherwise the neighbours of $z$ on the
path are $a$ and a subset of $\{b,d\}$. Here $z$ is distinct from the path
vertices, as $a$ misses $c,d$ and $b$ is adjacent to $c$. Only $\{a,d\}$ is compatible
with a faithful map to $C_5$. Indeed, if $a,b,c,d$ map to $1,2,3,4$
in cyclic order, then $z$ must map to $0$, the only neighbour of $1$
not adjacent to $3$. This gives the five-cycle $K_C$ marked twice on $bc$.
The leaf and the three other neighbourhoods are outside $\cP_5$, so
\begin{equation}\label{eq:closed}
 t_{K_C}\ge t_{K_P}^2-4\xi>1/30 .
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \foreach \u/\i in {a/0,b/1,c/2,d/3}{
    \node[vtx,label=below:$\u$] (\u) at (1.35*\i,0) {};
  }
  \node[vtx,label=above:$z$] (z) at (2.025,2.1) {};
  \draw (z)--(a)--(b) (c)--(d);
  \draw[double,double distance=1.1pt,thick] (b)--(c);
  \draw[nonedge] (z)--(c);
  \draw[dotted,thick] (z)--node[left]{$?$}(b) (z)--node[above right]{$?$}(d);
  \node at (2.025,-1.05) {$z\in N_H(a)\setminus N_H(c)$};
  \begin{scope}[shift={(9,1.05)}]
    \foreach \i in {0,...,4}{
      \node[vtx] (v\i) at ({90+72*\i}:1.3) {};
      \node at ({90+72*\i}:.89) {$v_{\i}$};
    }
    \draw[thick] (v1)--(v2)--(v3)--(v4)--(v0);
    \draw[double,double distance=1.1pt,thick] (v0)--(v1);
    \node[vtx,label=left:$z$] (u) at (-1.52,-1.85) {};
    \node[vtx,label=right:$z'$] (w) at (1.52,-1.85) {};
    \draw[blue!70!black] (v1)--(u)--(v3) (v2)--(w)--(v4);
    \draw[nonedge] (u)--(w);
    \node[vtx,label=above:$y$] (y) at (-1.65,1.5) {};
    \draw[red!75!black] (v0)--(y)--(v1);
    \node at (0,-2.38) {$z\in A_2,\quad z'\in A_3$};
  \end{scope}
\end{tikzpicture}
\caption{Dashed pairs are absent. On the left, an induced cycle requires $zd$ present and $zb$ absent.
On the right, $y$ has a bad signature and $zz'$ is a missing pair.}\label{fig:cycle}
\end{figure}

\smallskip\noindent\textbf{3. Reading the parts off a cycle.}
Draw a placement of $K_C$ as in~\eqref{eq:extensions}, writing
$v_0,\ldots,v_4$ for its vertices in cyclic order with marks on $v_0v_1$.
The \emph{signature} of $z$ is $\{i:zv_i\in E(H)\}$. Put
\[
 A_i=\{z:\text{the signature of }z\text{ is }\{i-1,i+1\}\}.
\]
These sets are disjoint and $v_i\in A_i$. Let $B$ count vertices outside all five sets with
nonempty signature, $F=\sum_i(D-d_H(v_i))$, and
$M$ count nonadjacent pairs between consecutive sets (Figure~\ref{fig:cycle}).

Every faithful map of the cycle to $C_5$ is an isomorphism. An added active
position must therefore have the signature of its image on the cycle, and
positions with the signatures of consecutive vertices must be adjacent. Thus each of the
following extensions gives a pattern outside $\cP_5$.
\begin{itemize}
\item For $B$, add a vertex with any of the $2^5-1-5=26$ other nonempty signatures.
\item For $F$, add a leaf at one of the five cycle positions.
\item For $M$, add two nonadjacent positions with signatures of $v_i,v_{i+1}$,
one pattern for each of the five choices of $i$.
\end{itemize}
Each counted object gives a placement extending the cycle. In particular
a missing pair has a unique order from $A_i$ to $A_{i+1}$, and dummy
neighbours count the degree deficits exactly. By~\eqref{eq:extensions},
\[
 \E(B+F)\le31D\,\xi/t_{K_C},\qquad
 \E M\le5D^2\,\xi/t_{K_C}.
\]

We bound the cost in vertices of obtaining the desired region. Write
$a_i=|A_{i-1}|+|A_{i+1}|$. All these vertices are neighbours of $v_i$,
and any other neighbour is counted in $B$, so $D-B-F\le a_i\le D$.
Since $\frac12\sum_j a_j$ counts the whole union and $a_{i-2}+a_{i+2}$
counts all but $A_i$,
\[
 |A_i|=\tfrac12\sum_j a_j-a_{i-2}-a_{i+2}\ge D/2-\tfrac52(B+F).
\]
Now remove every vertex missing more than $\eta D$ neighbours in its
two neighbouring sets. This removes at most $2M/(\eta D)$ vertices,
since each missing pair is counted at its two ends. Deleting vertices
can only decrease the number missed by each remaining vertex.
By~\eqref{eq:epsbound} and~\eqref{eq:closed},
\[
 \E\left[\tfrac52(B+F)+\frac{2M}{\eta D}\right]
 \le\left(\tfrac52\cdot31+\frac{10}{\eta}\right)\frac{D\xi}{t_{K_C}}
 <\eta D ,
\]
using $\eta\le1$ and $(\tfrac52\cdot31+10)\cdot30<10^4$.
Some cycle has this combined cost below $\eta D$.
It therefore leaves at least $(1/2-\eta)D$ vertices in
each set. These sets form the forbidden region.
\end{proof}

% =====================================================================================
\section{Extending a colouring across a region}\label{sec:extension}
% =====================================================================================

Fix $\eta=10^{-8}$, $D\ge10^9$ and an $\eta$-region $P_0,\ldots,P_4$
in $G$ with $\Delta(G)\le D$. Indices are modulo five. Write
$P=\bigcup_i P_i$ and $p_i=|P_i|$. Call $P_j$ \emph{heavy at} $x\notin P$
if $x$ has at least $0.99p_j$ neighbours there.
Enlarge the region by putting
\begin{equation}\label{eq:defR}
 R_i=P_i\cup\{x\notin P:P_{i-1},P_{i+1}\text{ are both heavy at }x\},
 \qquad R=\bigcup_i R_i .
\end{equation}
Thus for $x\notin R$ no two parts $P_j,P_{j+2}$ can both be heavy at $x$.

\begin{theorem}[Extension]\label{thm:extension}
Every strong edge-colouring of $G-R$ from $[\kD]$ extends to one of $G$
from the same palette, where $\kD=D^2+\lfloor D/2\rfloor^2$.
\end{theorem}

Call vertices and edges of $G-R$ \emph{exterior}. We have to colour the
edges meeting $R$ (Figure~\ref{fig:region}). A \emph{prescribed pair} consists of
two vertices in consecutive parts $R_i,R_{i+1}$. Most edges meeting $R$ are
\emph{prescribed edges}, that is, prescribed pairs that are adjacent. The other
prescribed pairs are \emph{missing}, and $m$ denotes their number.
Edges meeting $R$ that are not prescribed are \emph{irregular}, either interior
(both ends in $R$) or boundary (one end in $R$).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \foreach \i in {0,...,4}{ \coordinate (c\i) at ({90+72*\i}:2.2); }
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/0}{ \draw[band,line width=7pt] (c\i)--(c\j); }
  \foreach \i in {0,...,4}{
     \node[circle,draw,fill=white,minimum size=1.3cm] at (c\i) {};
     \node[circle,draw,densely dotted,fill=black!8,minimum size=.95cm,inner sep=0pt,font=\scriptsize] at (c\i) {};
  }
  \foreach \i/\a in {0/90,1/162,2/234,3/306,4/18}{
     \node[font=\scriptsize] at ($(c\i)+(\a:.24)$) {$P_{\i}$};
     \node at ($(c\i)+(\a:.95)$) {$R_{\i}$};
  }
  % a missing prescribed pair
  \coordinate (m2) at ($(c2)+(.3,-.32)$); \coordinate (m3) at ($(c3)+(-.3,-.32)$);
  \draw[nonedge,thick] (m2)--(m3);
  \node[vtx] at (m2) {}; \node[vtx] at (m3) {};
  \node[font=\scriptsize,red!75!black] at (0,-2.42) {missing pair};
  % an irregular interior edge
  \coordinate (i1) at ($(c1)+(.3,-.24)$); \coordinate (i4) at ($(c4)+(-.32,-.24)$);
  \draw[mka] (i1)--(i4);
  \node[vtx] at (i1) {}; \node[vtx] at (i4) {};
  \node[font=\scriptsize,blue!70!black] at (0,.2) {irregular interior edge};
  % an exterior vertex
  \node[vtx,label={[font=\footnotesize]above:$x$}] (x) at (5.0,-.55) {};
  \coordinate (b4) at ($(c4)+(.3,-.3)$); \coordinate (b3) at ($(c3)+(.34,.14)$); \coordinate (b3b) at ($(c3)+(.05,.4)$);
  \draw[mka] (x)--(b4) (x)--(b3) (x)--(b3b);
  \foreach \q in {b4,b3,b3b}{ \node[vtx] at (\q) {}; }
  \node[vtx] (x2) at (6.4,.25) {}; \node[vtx] (x3) at (6.5,-1.35) {};
  \draw[thick] (x)--(x2) (x)--(x3) (x2)--(x3);
  \node[font=\scriptsize,blue!70!black,anchor=west] at (3.2,-1.95) {boundary edges, $f_x=3$};
  \node[font=\scriptsize,align=left,anchor=west] at (6.7,-.55) {exterior edges,\\ already coloured};
\end{tikzpicture}
\caption{The enlarged region. Each part $R_i$ consists of $P_i$ (shaded) and a few added vertices.
Grey bands stand for the prescribed pairs. Almost all of them are edges, and the dashed pair is missing.
Blue edges are irregular. The vertex $x$ and the black edges are exterior.}\label{fig:region}
\end{figure}

We will partition the edges meeting $R$ into \emph{classes}, each a
singleton or two nonconflicting edges, and give the classes distinct
colours. To keep the count low we try to pair each boundary edge with a prescribed
edge. When a prescribed pair $xy$ is missing, edges at $x$ and $y$ that
would have conflicted through $xy$ can sometimes be paired too. This helps
cover the gap of $D/2-1/4$ between $5D^2/4$ and $\kD$ for odd $D$.
Finally Hall's theorem lets us take advantage of the fact that very few
colours can be forbidden on many classes at once.

The argument has three steps. We build the classes and bound their number $\nu$
in~\eqref{eq:nu}. If the classes cannot be coloured, Hall's theorem gives a family $S$
of classes with $b$ common forbidden colours, omitting $\ell$ classes, such that
$\nu+b>\kD+\ell$. We bound $b$ in~\eqref{eq:cover}. Together with exact counts of the part sizes,
the two bounds give $\nu+b\le\kD$, which is impossible, except in two cases close to the
extremal example for odd $D$. We treat these last. Table~\ref{tab:notation} lists the notation.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}ll@{}}
\hline
$p_i,\ r_i$ & sizes of $P_i$ and $R_i$\\
$\mu(v)$,\ $m$ & number of missing prescribed neighbours of $v\in R$, of all missing pairs;\ \ $\sum_v\mu(v)=2m$\\
extra neighbour & a neighbour of $v\in R_i$ outside $R_{i-1}\cup R_{i+1}$\\
$\delta_i,\ \Theta,\ E_*$ & deficit $D-r_{i-1}-r_{i+1}$;\ \ total deficit;\ \ number of prescribed pairs\\
$I$,\ $f_x$ & number of irregular interior edges, of neighbours in $R$ of an exterior vertex $x$\\
$\sigma_x$ & number of unpaired boundary edges at $x$ whose other end has few extra neighbours\\
$b_*$,\ $\nu$ & number of bonus merges at one missing pair, of classes\\
$S,\ b,\ \ell$ & family violating Hall's condition;\ \ number of its common forbidden colours, of classes not in it\\
$J_c$ & vertices of $R$ with an exterior neighbour on an exterior edge of colour $c$\\
\hline
\end{tabular}
\medskip
\caption{Notation of Section~\ref{sec:extension}.}\label{tab:notation}
\end{table}

\subsection{Size estimates and exact counts}
A vertex $v$ of $R_i$ has two prescribed parts $R_{i-1},R_{i+1}$. Write
$\mu(v)$ for the number of its missing prescribed neighbours and call
its neighbours outside these parts \emph{extra}. Write $r_i=|R_i|$.
We will use three bounds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{vi:size} The $R_i$ are disjoint and
\[
 (\tfrac12-\eta)D\le p_i\le(\tfrac12+2\eta)D,\qquad
 |R\setminus P|\le9\eta D,\qquad r_i\le(\tfrac12+11\eta)D .
\]
Indeed $p_i+p_{i+2}\le D+\eta D$ by considering any vertex of $P_{i+1}$.
This gives the upper bound on $p_i$ from the lower bound on $p_{i+2}$.
No vertex outside $P$ has three heavy parts, since
$3\cdot0.99(\tfrac12-\eta)>1$. Thus the enlarged parts are disjoint.
A vertex of $P_i$ has at least $(1-3\eta)D$ neighbours in $P_{i-1}\cup P_{i+1}$,
so at most $3\eta D$ others. At most $3\eta D|P|\le8\eta D^2$ edges
leave $P$, and each added vertex uses at least $0.99(1-2\eta)D>0.98D$
of them. This gives the remaining bounds.
\item\label{vi:vertex} Every $v\in R_i$ has at least $0.49D$ neighbours in
each of $P_{i-1},P_{i+1}$, fewer than $0.011D$ extra neighbours and
$\mu(v)<0.011D$. Indeed it sees at least $0.99p_j$ vertices in each
of the two parts. This is by enlargement for an added vertex, and
by the region condition for an original one since $\eta D\le0.01p_j$. This leaves
at most $D-0.99(1-2\eta)D$ extra neighbours, and
$\mu(v)\le0.01(p_{i-1}+p_{i+1})+9\eta D$.
\item\label{vi:edges} We have $m\le2\eta D^2$ and at most $9\eta D^2$ irregular
edges. Inside $P$ there are at most $|P|\eta D/2$ missing pairs,
and at most $3\eta D|P|$ irregular edges touch $P$. Each of the at most
$9\eta D$ added vertices contributes at most $0.011D$ more to either bound.
\end{enumerate}

\subsubsection*{Deficits}
In a blow-up of $C_5$ in which every vertex has degree $D$, every edge is prescribed. In general the
\emph{deficit} of $R_i$ measures how many further neighbours its vertices may have.
Define it, its total over the five parts and the number of prescribed pairs by
\[
 \delta_i=D-r_{i-1}-r_{i+1},\qquad
 \Theta=\sum_i\delta_i=5D-2\sum_i r_i,\qquad E_*=\sum_i r_i r_{i+1}.
\]
Thus $\Theta$ has the parity of $D$. The same five-cycle inversion as
in Section~\ref{sec:stability} gives
\begin{equation}\label{eq:ri}
 r_i=\frac{D-\Theta}{2}+\delta_{i-2}+\delta_{i+2},
\end{equation}
since $\delta_{i-2}+\delta_{i+2}=2D-\sum_{j\ne i}r_j$.
Counting both ends of prescribed pairs gives $2E_*=\sum_i r_i(D-\delta_i)$,
so
\begin{equation}\label{eq:core-identity}
 E_*=\tfrac54D^2-\tfrac14D\Theta-\tfrac12\sum_i r_i\delta_i .
\end{equation}

Let $I$ count irregular interior edges and $f_x=|N_G(x)\cap R|$ for
exterior $x$. A vertex $v\in R_i$ has $D-\delta_i-\mu(v)$ prescribed
neighbours, hence at most $\delta_i+\mu(v)$ extras. An irregular interior
edge uses one extra at each end, a boundary edge just one in $R$.
Since $\sum_{v\in R}\mu(v)=2m$, summing over $R$ gives
\begin{equation}\label{eq:core-budget}
 2I+\sum_{x\notin R}f_x\le\sum_i r_i\delta_i+2m .
\end{equation}
To see the problem with giving every edge its own colour, consider
$m=0$. Substituting~\eqref{eq:core-budget} into~\eqref{eq:core-identity}
gives $E_*+I+\sum_x f_x\le 5D^2/4-D\Theta/4+\tfrac12\sum_x f_x$.
Half the boundary cost is still present, even before accounting for
forbidden colours.
If $\delta_i<0$, every vertex in $R_i$ misses at least $-\delta_i$
prescribed neighbours. In particular
\begin{equation}\label{eq:negative}
 \sum_{\delta_i<0}r_i|\delta_i|\le 2m.
\end{equation}

\subsection{Building the classes}
Start with singletons. Each operation below merges two singletons
and chooses two auxiliary vertices in $P$. First we pair certain
irregular edges with prescribed edges. Then at each missing pair we
merge five pairs of prescribed edges, with
\[
 b_*=\begin{cases}
 \lfloor 0.4D\rfloor & m>0,\\
 0 & m=0
 \end{cases}
\]
additional merges at one fixed missing pair if any exists.
The five merges will cover the terms proportional to $m$ in our count.
The extra merges save a linear number of colours even for $m=1$.

Never choose a vertex as auxiliary after it has served $\lfloor 10^{-3}D\rfloor$
times. Call such vertices exhausted. By \ref{vi:edges}, at any stage there are
at most
\begin{equation}\label{eq:exhausted}
 \frac{2(9\eta D^2+5m+b_*)}{\lfloor10^{-3}D\rfloor}
 \le\frac{2(19\eta D^2+0.4D)}{10^{-3}D-1}<0.0005D
\end{equation}
exhausted vertices. Each auxiliary use merges just one prescribed edge
at that vertex.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{scope}
  \node[vtx,label=above:{$x\notin R$}] (x) at (0,1.55) {};
  \node[vtx,label=above:{$z\in R_i$}] (z) at (3.4,1.55) {};
  \node[vtx,label=below:{$a\in P_{i-2}$}] (a) at (0,0) {};
  \node[vtx,label=below:{$b\in P_{i+2}$}] (b) at (3.4,0) {};
  \draw[mka] (x)--(z) (a)--(b);
  \draw[nonedge] (x)--(a)--(z)--(b)--(x);
  \node at (1.7,-1) {Boundary edge $xz$};
\end{scope}
\begin{scope}[shift={(7.5,0)}]
  \node[vtx,label=above:{$x\in R_i$}] (x) at (0,1.55) {};
  \node[vtx,label=above:{$y\in R_{i+1}$}] (y) at (3.4,1.55) {};
  \node[vtx,label=below:{$p\in P_{i-1}$}] (p) at (0,0) {};
  \node[vtx,label=below:{$q\in P_{i+2}$}] (q) at (3.4,0) {};
  \draw[mka] (x)--(p) (y)--(q);
  \draw[nonedge] (x)--(y)--(p)--(q)--(x);
  \node at (1.7,-1) {Missing pair $xy$};
\end{scope}
\end{tikzpicture}
\caption{The two ways to merge singletons. Each new class consists of the
two thick edges. All four dashed pairs must be absent.}\label{fig:pairing}
\end{figure}

\subsubsection*{Pairing irregular edges}
Consider a boundary edge $xz$ with $x\notin R$, $z\in R_i$. Pair it if
\begin{itemize}
\item $z$ has at most $10\eta D$ extra neighbours, and
\item neither $P_{i-2}$ nor $P_{i+2}$ is heavy at $x$.
\end{itemize}
The two far parts $P_{i-2},P_{i+2}$ are consecutive. Choose unexhausted
$a,b$ in these respective parts outside $N_G(x)\cup N_G(z)$ with $ab$
still a singleton, and merge $xz$ with $ab$ (Figure~\ref{fig:pairing}).
Such a choice exists. Each far part $P_j$ is not heavy at $x$ and its vertices
in $N_G(z)$ are extra neighbours of $z$. So it offers more than $0.01p_j-10\eta D>0.004D$
vertices before excluding exhausted ones. Choose $a$ first.
When choosing $b$, at most $\eta D$ further choices fail because $ab$
is missing, and at most $0.001D$ because it has been used, since so
far both endpoints of each merged prescribed edge were auxiliary.
This leaves at least $(0.004-0.0005-\eta-0.001)D>0$ choices.

In the special case $m=0$, $\Theta=1$, also pair every irregular interior
edge. Indeed~\eqref{eq:negative} gives nonnegative deficits, so just one
part $R_i$ has deficit one. Only its vertices can have extra neighbours,
at most one each. Hence both ends of each such edge belong to $R_i$ and
have no neighbours in the two far parts. Use the same choice of $ab$
there, now starting with all vertices of each far part.

\smallskip\noindent\emph{Which boundary edges can remain single?}
First, if $z\in R_i$ has $t>10\eta D$ extra neighbours then
$\delta_i\le 2\eta D$ by the lower bound on part sizes. Thus
$\mu(z)\ge t-\delta_i>4t/5$. Summing the bound $t<5\mu(z)/4$
over such vertices accounts for at most $\tfrac54\sum_{z\in R}\mu(z)
=\tfrac52m$ boundary edges.

For each exterior $x$, let $\sigma_x$ count the remaining single boundary
edges $xz$ at $x$ in which $z$ satisfies the first condition, that is, has at most $10\eta D$ extra neighbours. We claim
\begin{equation}\label{eq:sigma}
 \sigma_x\le \frac{f_x^2}{1.6D}.
\end{equation}
If $\sigma_x>0$, some boundary edge at $x$ met the first condition and was not paired, so some $P_j$ is heavy at $x$. By~\eqref{eq:defR}
neither $P_{j-2}$ nor $P_{j+2}$ is heavy there, so all edges from $x$ to
$P_j$ were paired, since vertices of $P_j$ have at most $3\eta D$ extras.
Thus $\sigma_x\le f_x-0.99p_j\le f_x-0.4D\le f_x^2/(1.6D)$,
the last inequality being $(f_x-0.8D)^2\ge0$.

\subsubsection*{Merging at missing pairs}
For each missing pair $xy$ with $x\in R_i$, $y\in R_{i+1}$ make the
promised five merges, and $b_*$ more at the chosen pair. Each time
choose unexhausted $p\in P_{i-1}$ and $q\in P_{i+2}$ so that
$xp,yq$ are singleton edges, $p$ misses $y$ and $q$ misses both $x$
and $p$. The four vertices lie in distinct parts. Since $xy$ is missing,
all four cross pairs are absent, so we can merge $xp$ and $yq$
(Figure~\ref{fig:pairing}).

For either choice start with at least $0.49D$ neighbours of the relevant
endpoint by \ref{vi:vertex}. Consider $p$ first. At most $0.011D$ are
neighbours of $y$, since they would be extra there. Previously merged
edges at $x$ of the form $xp$ came from two sources.
\begin{itemize}
\item If $x$ was auxiliary, there are at most $0.001D$ such edges.
\item Otherwise the merge was at a missing pair containing $x$, accounting
for at most $5\mu(x)+b_*<0.455D$ edges.
\end{itemize}
After also excluding exhausted vertices we have more than
$(0.49-0.011-0.001-0.455-0.0005)D>0.02D$ choices.
For $q$ the same bounds hold with $x,y$ exchanged. Avoiding neighbours
of $p$ costs at most another $3\eta D$, since $P_{i+2}$ is not a
prescribed part for $p$.

\subsubsection*{Class count}
Of the $E_*-m$ present prescribed pairs, we merged $5m+b_*$ pairs of
edges with one another. Pairing an irregular edge with a prescribed
edge leaves the number of classes containing prescribed edges unchanged.
The remaining classes are single irregular edges. Thus the total number
$\nu$ of classes satisfies
\begin{equation}\label{eq:nu}
 \nu\le E_*-6m-b_*+I+\tfrac52m+\sum_{x\notin R}\sigma_x .
\end{equation}

\subsection{What would a failure of Hall's condition look like?}
Fix the given exterior colouring. For each class list all colours except
those of exterior edges conflicting with a member. Distinct representatives
give the required extension. Indeed conflicts between exterior edges are
unchanged in the induced graph $G-R$, the lists handle conflicts with
exterior edges, and each class is an induced matching.

Suppose no such representatives exist. By Hall's theorem~\cite{Hall}
some nonempty family $S$ of classes sees fewer than $|S|$ colours in the
union of its lists. Write $b$ for the number of colours forbidden on
\emph{every} member of $S$ and $\ell=\nu-|S|$ for the number of classes
omitted. Thus
\begin{equation}\label{eq:hall}
 |S|>\kD-b,\qquad\text{equivalently}\qquad \nu+b>\kD+\ell .
\end{equation}

\subsubsection*{Almost all prescribed pairs occur as singletons in $S$}
A conflicting exterior edge must touch an exterior vertex in the closed
neighbourhood of an endpoint of the class. A class contains at most one
exterior vertex $x$, on a boundary edge. Then $x$ and its exterior neighbours
number at most $D$ (it has a neighbour in $R$), and there are at most three further endpoints, in $R$.
Each endpoint in $R$ has fewer than $0.011D$ exterior neighbours by
\ref{vi:vertex}. Each of these exterior vertices sees at most $D$
colours. Thus at most $1.04D^2$ colours are forbidden on any class,
using $(1+3\cdot0.011)D^2$ for classes with $x$, and $4\cdot0.011D^2$
otherwise. The list of any one member of $S$ thus has at least $\kD-1.04D^2$ colours,
and $S$ sees fewer than $|S|$ colours, so $|S|>\kD-1.04D^2>0.2D^2$.

Call a class exceptional here unless it is a singleton prescribed
edge inside $P$. Each exception either contains an irregular edge, meets
$R\setminus P$, or was merged at a missing pair. A vertex in $R\setminus P$ is in
at most $D$ classes, so by \ref{vi:size} and
\ref{vi:edges} these account for at most
\[
 9\eta D^2+9\eta D^2+5m+b_*<30\eta D^2 .
\]
As $30\eta<0.2$, $S$ contains a singleton prescribed edge in $P$. Its two ends
have at most $6\eta D$ exterior neighbours altogether, so $b\le6\eta D^2$.
Using~\eqref{eq:hall} again, $S$ contains more than $\kD-36\eta D^2$
singleton prescribed edges. Since
$E_*\le 5(\tfrac12+11\eta)^2D^2\le(\tfrac54+56\eta)D^2$, the number of
prescribed pairs missing from $S$ as singletons is less than
\begin{equation}\label{eq:absent}
 92\eta D^2+D/2<100\eta D^2=10^{-6}D^2.
\end{equation}

\subsubsection*{Common forbidden colours}
For each colour $c$ counted by $b$, let $J_c$ consist of the vertices
of $R$ with an exterior neighbour incident with an exterior edge of
colour $c$. Every singleton prescribed edge of $S$ has an endpoint
in $J_c$, since it must conflict with an exterior edge of colour $c$
via an edge joining their endpoints. Consequently
\begin{equation}\label{eq:coverparts}
 \{i:|R_i\setminus J_c|>0.01D\}\quad\text{contains no consecutive indices}.
\end{equation}
Otherwise more than $10^{-4}D^2$ prescribed pairs could not be singletons
of $S$, contradicting~\eqref{eq:absent}. At most two indices belong to
this set, so $|J_c|\ge3(\tfrac12-\eta-0.01)D>4D/3$.
On the other hand an exterior vertex $x$ can witness membership in $J_c$
for at most $f_x$ vertices and at most $D-f_x$ colours, as
$x$ already has $f_x$ neighbours in $R$. Counting the pairs $(c,v)$ with $v\in J_c$ in these two ways gives
\begin{equation}\label{eq:cover}
 \frac{4D}3 b\le\sum_c|J_c|\le\sum_{x\notin R} f_x(D-f_x),
 \qquad b\le\frac{3}{4D}\sum_{x\notin R} f_x(D-f_x).
\end{equation}

\subsection{Paying for the common forbidden colours}
Crucially, the quadratic term in~\eqref{eq:cover} pays for the unpaired
edges in~\eqref{eq:sigma}. For each $x$,
\[
 \sigma_x+\frac{3f_x(D-f_x)}{4D}
 \le\frac{f_x^2}{1.6D}+\frac{3f_x}{4}-\frac{3f_x^2}{4D}
 \le\frac34 f_x .
\]
Insert this and~\eqref{eq:cover} into~\eqref{eq:nu}, and use $I\le\tfrac32I$. Then the degree budget~\eqref{eq:core-budget} and
the identity~\eqref{eq:core-identity} give
\begin{align*}
 \nu+b
 &\le E_*-\tfrac72m-b_*+\tfrac34\Bigl(2I+\sum_{x\notin R}f_x\Bigr)\\
 &\le \tfrac54D^2-\tfrac14D\Theta+\tfrac14\sum_i r_i\delta_i-2m-b_*\\
 &=\tfrac54D^2-\tfrac14\sum_i(D-r_i)\delta_i-2m-b_* .
\end{align*}
For negative deficits, $D-r_i\le2r_i$, so their contribution is at most
$m$ by~\eqref{eq:negative}. For positive deficits, $(D-r_i)/4>0.12D$
by \ref{vi:size}. Thus
\begin{equation}\label{eq:general}
 \nu+b\le\tfrac54D^2-0.12D\sum_i(\delta_i)_+-m-b_* .
\end{equation}

For even $D$ this contradicts~\eqref{eq:hall}. For odd $D$, a saving
of $D/2$ suffices since $\kD=5D^2/4-D/2+1/4$.
If some $\delta_i<0$, then $2m\ge r_i>0.4D$ by~\eqref{eq:negative},
so $m+b_*>D/2$. Otherwise $\Theta$ is positive and odd.
If $m>0$ we save at least $0.12D+1+\lfloor0.4D\rfloor>D/2$.
If $\Theta\ge5$ we save at least $0.6D$.
Hence a failure requires
\begin{equation}\label{eq:tight}
 D\text{ odd},\qquad m=0,\qquad \delta_i\ge0,\qquad \Theta\in\{1,3\}.
\end{equation}

\subsection{The last two cases}
Under~\eqref{eq:tight} all prescribed pairs are edges, and vertices
in $R_i$ have at most $\delta_i$ extra neighbours. In particular every
part of deficit zero is disjoint from every $J_c$. If $b>0$, such parts
cannot be consecutive by~\eqref{eq:coverparts}.

\subsubsection*{Total deficit one}
Let $R_j$ have the unique positive deficit (Figure~\ref{fig:tight}, left). Then $r_j=(D-1)/2$
by~\eqref{eq:ri}, so
\[
 E_*=\tfrac54D^2-\tfrac14D-\tfrac14(D-1)=\kD .
\]
Only vertices in $R_j$ can have extra neighbours, at most one each.
Thus every boundary edge meets the pairing conditions, since $1\le10\eta D$
and neither far part has any exterior neighbours. All irregular interior
edges were paired too, so $\nu=E_*$. There are consecutive zero deficits,
hence $b=0$, contradicting~\eqref{eq:hall}.

\subsubsection*{Total deficit three}
Write $F=\sum_{x\notin R}\sigma_x$. By~\eqref{eq:nu}, $\nu\le E_*+I+F$.
If $b=0$, use $f_x\le D$ in~\eqref{eq:sigma} to get
$I+F\le(2I+\sum_x f_x)/1.6\le\sum_i r_i\delta_i/1.6$. Thus
\[
 \nu\le\tfrac54D^2-\tfrac34D+\tfrac18\sum_i r_i\delta_i
 \le\tfrac54D^2-\tfrac34D+\tfrac18\cdot3\cdot0.501D<\kD ,
\]
again impossible.

Suppose $b>0$. At least two deficits vanish, and no two zeros are
consecutive. There can be at most two such zeros on the five-cycle, so
the other three deficits must all be one. Up to symmetry
$(\delta_0,\ldots,\delta_4)=(0,1,0,1,1)$, and~\eqref{eq:ri} gives the sizes in
Figure~\ref{fig:tight}. Hence
\[
 \sum_i r_i\delta_i=r_1+r_3+r_4=\frac{3D-1}2,\qquad
 E_*=\tfrac54D^2-\tfrac34D-\tfrac{3D-1}4=\kD-D.
\]
By~\eqref{eq:hall} it suffices to prove $I+F+b\le D+\ell$. Every part of deficit one is consecutive
to a part of deficit zero. We use the edges between such parts twice.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}
  \foreach \i in {0,...,4}{ \coordinate (c\i) at ({90+72*\i}:1.15); }
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/0}{ \draw[band,line width=3.5pt] (c\i)--(c\j); }
  \foreach \i/\d/\f/\s/\an in {0/0/white/-/south,1/1/black!20/-/east,2/0/white/-/north east,3/0/white/+/north west,4/0/white/+/west}{
     \node[circle,draw,fill=\f,inner sep=2.2pt] (n\i) at (c\i) {$\d$};
     \node[font=\scriptsize,anchor=\an] at ({90+72*\i}:1.5) {$r_{\i}=\frac{D\s1}{2}$};
  }
  \node at (0,-2.05) {$\Theta=1$:\quad $E_*=\kD$};
  \end{scope}
  \begin{scope}[shift={(7.2,0)}]
  \foreach \i in {0,...,4}{ \coordinate (c\i) at ({90+72*\i}:1.15); }
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/0}{ \draw[band,line width=3.5pt] (c\i)--(c\j); }
  \foreach \i/\d/\f/\s/\an in {0/0/white/-/south,1/1/black!20/+/east,2/0/white/-/north east,3/1/black!20/-/north west,4/1/black!20/-/west}{
     \node[circle,draw,fill=\f,inner sep=2.2pt] (n\i) at (c\i) {$\d$};
     \node[font=\scriptsize,anchor=\an] at ({90+72*\i}:1.5) {$r_{\i}=\frac{D\s1}{2}$};
  }
  \node at (0,-2.05) {$\Theta=3$ and $b>0$:\quad $E_*=\kD-D$};
  \end{scope}
\end{tikzpicture}
\caption{The two cases left by~\eqref{eq:tight}. Each part $R_i$ shows its deficit $\delta_i$, with its
size from~\eqref{eq:ri} beside it. Only vertices in the shaded parts can have extra neighbours, at most one each.
On the left the unique positive deficit is placed at $R_1$.}\label{fig:tight}
\end{figure}

\smallskip\noindent\emph{First, $\ell\ge I$.}
Each irregular interior edge uses the only possible extra neighbour at
both ends, so these edges are disjoint. Choose one endpoint $u$ of each
and a consecutive part of deficit zero. Among the edges from $u$ to
that part at most $0.001D$ were merged, since $m=0$ and each such use
of $u$ was auxiliary. The part has size at least $0.49D$, so choose one
remaining singleton. Neither endpoint
has an exterior neighbour, so this class has no forbidden colour. Since $b>0$ colours
are forbidden on every member of $S$, it is not in $S$. These singletons are distinct, since $u$ is their unique endpoint
in a part of positive deficit. So at least $I$ classes are omitted from $S$.

\smallskip\noindent\emph{Second, $F+b\le D$.}
Take any set of at least $0.49D$ vertices in a part of deficit one.
Some singleton in $S$ joins this set to a consecutive part of deficit
zero, since otherwise at least $(0.49D)^2$ pairs would be absent,
contrary to~\eqref{eq:absent}. Its endpoint in the chosen set has at most
one exterior neighbour, the other endpoint none. As $b>0$ the former
must have an exterior neighbour. Thus all $b$ colours must
occur on exterior edges incident with that one neighbour. In particular
$b\le D$.

Now for each $x$ with $\sigma_x>0$, take as the set its neighbours
in a heavy $P_j$, which exists by the proof of~\eqref{eq:sigma}.
There are at least $0.99p_j>0.49D$ of them. They have the exterior neighbour $x$, so $R_j$ has deficit one.
The exterior neighbour just found must be $x$. Thus all $b$ colours occur on the at most
$D-f_x$ exterior edges at $x$, and $f_x\le D-b$.
Using~\eqref{eq:sigma} and~\eqref{eq:core-budget},
\[
 F\le\sum_{x:\sigma_x>0}\frac{f_x^2}{1.6D}
 \le\frac{D-b}{1.6D}\sum_{x\notin R} f_x
 \le\frac{D-b}{1.6D}\cdot\frac{3D-1}{2}\le D-b .
\]
Together these estimates give $\nu+b\le \kD-D+I+F+b\le\kD+\ell$,
the final contradiction to~\eqref{eq:hall}. This proves Theorem~\ref{thm:extension}. \qed

% =====================================================================================
\section{Proof of Theorem~\ref{thm:main}}\label{sec:mainproof}
% =====================================================================================

Take $\eta=10^{-8}$ and $\beta=10^{-8}\eta^2=10^{-24}$. Let $D_0$
be the threshold from Proposition~\ref{prop:interface} with
$\Lambda=5/2-\beta$ and $\eps=\beta/4$. Set
\[
 \Delta_0=\max\{D_0,\lceil2/\beta\rceil+1\}.
\]
Fix $D\ge\Delta_0$, so $D\ge10^9$ and $\beta D>2$. If some graph of
maximum degree at most $D$ needs more than $\kD$ colours, choose such
a $G$ with the fewest vertices.

An $\eta$-region in $G$ would give a nonempty enlarged region $R$
by~\eqref{eq:defR}. By minimality $G-R$ admits a strong edge-colouring
from $[\kD]$, which extends to $G$ by Theorem~\ref{thm:extension}.
Hence $G$ has no $\eta$-region. Neither does any induced subgraph,
since its region would also be one in $G$. Applying Lemma~\ref{lem:stability}
to all these subgraphs gives precisely the loss inequality with constant
$\Lambda$ (Definition~\ref{def:LI}). Proposition~\ref{prop:interface} gives
\[
 \chis(G)\le(\Lambda/2+\eps)D^2
 =\tfrac54D^2-\tfrac\beta4 D^2
 <\tfrac54D^2-\tfrac12 D\le\kD ,
\]
where the strict inequality uses $\beta D>2$. This contradiction proves
the bound for all graphs of maximum degree at most $D$. Take $D=\Delta$. \qed

\section{Concluding remarks}

The only computer-assisted step of the proof is Claim~\ref{claim:cert}, which enters through
Proposition~\ref{prop:slack}. Through
Theorem~\ref{thm:frac} it implies that every set of pairwise conflicting edges in a graph of maximum degree
$\Delta$ has size at most $\frac54\Delta^2$. The best bound on this quantity obtained by counting is
$\frac{2607}{1987}\Delta^2$~\cite{KMP}, and the proof of the strong clique conjecture announced
in~\cite{LQYS} also uses flag algebras. A proof of the loss inequality with constant $\frac52$ without computer assistance
would therefore be of interest. Using configurations on at most six positions we did not find a
certificate for the constant $\frac52$, even for triangle-free hosts. Our search does not exclude such a
certificate.

\section*{Statement of AI use}
The authors suggested investigating the fractional
version of the conjecture via random greedy induced
matchings and exploring whether flag algebra
techniques could be used to analyse this process.
These ideas were developed further through
discussions with ChatGPT, leading to the proof
presented in this paper.

\clearpage
\appendix
\section{How to check the proof}\label{app:verify}

\begingroup
\small
\subsection*{The flag algebra certificate}
Claim~\ref{claim:cert} is a finite statement. To verify it, take one representative of each connected
graph on $a$ vertices, $2\le a\le7$, choose two marks and distribute at most $7-a$ leaves among the
vertices, and remove duplicates up to isomorphism. For orders $2$ through $7$ the respective numbers of patterns are
$1,5,36,273,2{,}926,44{,}662$, giving $47{,}903$ in total. A pattern lies in $\cP_5$ if it has no leaves and one
of the $5^a$ maps of its positions to $C_5$ is faithful. Compute the degree identities and the objective as
in Lemma~\ref{lem:rows}, compute the gluings of each pair of flags in each list, and evaluate the residuals
$r_K$ in exact rational arithmetic. Table~\ref{tab:sizes} records the sizes involved.

\begin{table}[h]
\centering
\begin{tabular}{@{}lr@{}}
\hline
Patterns & $47{,}903$\\
Patterns in $\cP_5$ & $259$\\
Degree identities & $15{,}453$\\
Lists of flags (types with at most five positions) & $207$\\
Largest list of flags & $450$\\
Outer products $vv^{\top}$ in the certificate & $15{,}242$\\
\hline
\end{tabular}
\medskip
\caption{The size of the certificate.}\label{tab:sizes}
\end{table}

We found the certificate by solving the semidefinite program numerically and rounding the solution.
Equality for the balanced blow-up forces every vector $v_{jh}$ with $\lambda_{jh}>0$ to lie in the kernel of
$M_j(t^*)$, where $t^*$ is the density vector of the balanced blow-up with equal weights. These kernels have
codimension at most $8$, and restricting the search to them allowed us to round to an exact solution with
$r_K=0$ on $\cP_5$.

The two programs below check Claim~\ref{claim:cert} for all $47{,}903$ patterns. The proof of
Proposition~\ref{prop:slack} then uses Lemma~\ref{lem:rows}. Neither the numerical search nor Lean is needed
to check the certificate.

\smallskip
\noindent\textit{Files.}
Download \href{https://github.com/methuku-git-hub/erdos-nesetril-certificate/raw/\certcommit/EN_exact_certificate_and_data.zip}{\textcolor{blue!60!black}{\texttt{EN\_exact\_certificate\_and\_data.zip}}}
from the \href{https://github.com/methuku-git-hub/erdos-nesetril-certificate}{\textcolor{blue!60!black}{certificate repository}}~\cite{data}.
Its \mbox{SHA-256} digest is
\begin{center}
{\small\ttfamily \certsha}
\end{center}
Extract it into a fresh directory. The file \texttt{README.md} describes the encoding, and
\texttt{SHA256SUMS} gives the digests of the individual files.

\smallskip
\noindent\textit{Verification.}
Change to the extracted directory containing \texttt{verify.py}. In a Python~3
environment with pip and assertions enabled, run
\begin{verbatim}
    python -m pip install numpy scipy networkx
    python verify.py
\end{verbatim}
Use \texttt{python3} or \texttt{py} in place of \texttt{python} if necessary.
Omit \texttt{-O} and \texttt{-OO} and unset \texttt{PYTHONOPTIMIZE}.
The wrapper checks the file digests and parameters before running the two programs.
It prints \mbox{\texttt{BOTH CHECKS PASSED}} on success. To run the programs separately, use
\begin{verbatim}
    python check_certificate.py certificate_general.json
    python check2.py certificate_standalone.json
\end{verbatim}
We ran the checks with Python~3.14.8, NumPy~2.4.0, SciPy~1.16.3 and NetworkX~3.7.
Each program should print \texttt{CERTIFICATE VERIFIED}. Both compute the residuals in
rational arithmetic. They give $r_K=0$ on all $259$ patterns in $\cP_5$ and
$r_K\le-2.998\cdot10^{-4}$ on each of the remaining $47{,}644$ patterns.
The $18{,}232$ nonzero degree rows include repetitions and represent $15{,}453$ distinct identities.

\smallskip
\noindent\textit{Comparison of the two generators.}
In a fresh extraction with no cached \texttt{.pkl} files, run
\begin{verbatim}
    python compare1.py
    python compare2.py 0 1
\end{verbatim}
The first program should report \texttt{True} for each comparison of patterns, degree identities
and objective coefficients. The second checks all $1{,}231{,}161$ upper-triangular entries in the
$207$ lists and should end with
\begin{verbatim}
    PART DONE 0 blocks 207 entries 1231161 total mismatches 0
\end{verbatim}

\subsection*{The Lean proof}
The \href{https://github.com/methuku-git-hub/erdos-nesetril-lean/blob/\leancommit/ENPalomar/Solution.lean}{\textcolor{blue!60!black}{Lean formalization}}~\cite{lean}
contains formal proofs of Proposition~\ref{prop:slack} and of Theorems~\ref{thm:main} and~\ref{thm:frac}.
Its proof of Theorem~\ref{thm:main} formalizes an earlier version of the argument of
Sections~\ref{sec:samplers}--\ref{sec:mainproof}. That version follows the same strategy, but it uses different
explicit constants and organises the stability and extension steps differently. The statements of
the three results are the ones given here. The formalization uses finitely many time slots
for the clocks in Section~\ref{sec:samplers} and bounds the error from simultaneous rings.
For Theorem~\ref{thm:frac}, it iterates the one-step bound of Section~\ref{sec:process}
by induction on the number of vertices.

The $207$ contributing lists retain their original indices in Lean, leaving $144$ indices unused.
In $70$ lists the encoding keeps redundant positions. To recover the lists in~\cite{data}, delete
inactive positions with no active neighbour. When two flags become identical, add their
coordinates in each $v_{jh}$. The \href{https://github.com/methuku-git-hub/erdos-nesetril-lean/tree/\leancommit/paper-checks}{\textcolor{blue!60!black}{comparison programs}}
check that this preserves the sum of squares.

With Git and \href{https://github.com/leanprover/elan}{\textcolor{blue!60!black}{Elan}} installed, run
\begin{verbatim}
    git clone https://github.com/methuku-git-hub/erdos-nesetril-lean
    cd erdos-nesetril-lean
    git checkout 2928ef5789f42bd9859f6dc562f6d54288f79431
    lake exe cache get
    lake --fail-fast build ENPalomar.Challenge ENPalomar.Solution EN
\end{verbatim}
The build with Lean~4.35.0 can take several hours.
In \href{https://github.com/methuku-git-hub/erdos-nesetril-lean/blob/\leancommit/ENPalomar/Solution.lean}{\textcolor{blue!60!black}{\texttt{ENPalomar/Solution.lean}}},
\texttt{EN.mainInequality} proves Proposition~\ref{prop:slack} and
\texttt{EN.erdosNesetrilLarge} proves Theorem~\ref{thm:main}.
For Theorem~\ref{thm:frac}, see
\texttt{EN.fractionalStrongColouring} and \texttt{EN.strongCliqueBound}
in \href{https://github.com/methuku-git-hub/erdos-nesetril-lean/blob/\leancommit/EN.lean}{\textcolor{blue!60!black}{\texttt{EN.lean}}}.

The statement of Theorem~\ref{thm:main} in
\href{https://github.com/methuku-git-hub/erdos-nesetril-lean/blob/\leancommit/ENPalomar/Challenge.lean}{\textcolor{blue!60!black}{\texttt{ENPalomar/Challenge.lean}}}
has a \texttt{sorry} placeholder. The proof does not import this file.
To compare the proof with this target on Linux,
install \texttt{bubblewrap} and run
\begin{verbatim}
    lake comparator --config comparator.json --paranoid
\end{verbatim}
\endgroup

\end{document}